\documentclass[a4paper,10pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[a4paper,hmargin=0.95in,vmargin=0.86in]{geometry}
\usepackage{tikz}
\usepackage{url}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\usepackage{etoolbox}
\appto\normalsize{\abovedisplayskip=4.5pt plus 3pt minus 2pt \belowdisplayskip=\abovedisplayskip \abovedisplayshortskip=2pt plus 2pt \belowdisplayshortskip=4pt plus 2pt minus 1pt}
\setlist{topsep=2pt,itemsep=1pt,parsep=0pt}
\allowdisplaybreaks[2]

\newcommand{\PP}{\mathbb{P}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\e}{\mathrm{e}}

\newcommand{\I}{\mathcal{I}}
\newcommand{\A}{\mathcal{A}}
\newcommand{\ZZ}{\mathcal{Z}}
\newcommand{\X}{\mathcal{X}}

\newcommand{\cK}{\mathcal{K}}
\newcommand{\En}{\mathcal{E}}
\newcommand{\eps}{\varepsilon}
\newcommand{\1}{\mathbf{1}}
\newcommand{\nloc}{n_{\mathrm{loc}}}
\newcommand{\sm}{\smallsetminus}
\newcommand{\sq}{\mathbin{\square}}

\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\pdftrailerid{}
\hypersetup{pdftitle={Gray codes for independent sets in graphs of bounded degree},pdfauthor={Emma Vine},pdfdisplaydoctitle=true}

\begin{document}

\title[Gray codes for independent sets]{Gray codes for independent sets\\ in graphs of bounded degree}
\author{Emma Vine}
\email{emma.vine000@gmail.com}
\subjclass[2020]{Primary 05C45; Secondary 05C69, 05C70, 60J10}
\keywords{Independent set, combinatorial Gray code, Hamilton cycle, independence polynomial, parity, Glauber dynamics}

\begin{abstract}
The independent sets of a graph $H$ are the vertices of a graph $\I(H)$, in which two of them are adjacent if they differ by one vertex. If $\I(H)$ has a Hamilton cycle, then $H$ has as many independent sets of even size as of odd size; if it has a Hamilton path, the two numbers differ by at most one. We ask whether this necessary condition is sufficient for large graphs of maximum degree at most $\Delta$. We prove that it is for all large bipartite graphs and all large line graphs of bounded degree, whatever the bound, and for all large graphs of maximum degree at most $7$. It is not sufficient for $\Delta\ge38$: there are arbitrarily large connected graphs of maximum degree at most $38$ which satisfy the parity condition while $\I(H)$ has no perfect matching. An explicit graph with $114$ vertices shows the obstruction and can be checked by hand. The degrees $8$ to $37$ remain open. The positive results rest on an earlier theorem of the author on Hamilton cycles with prescribed marginals. The main ones have been verified in Lean~4, without additional hypotheses, and so has the existence of arbitrarily large counterexamples.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}
Let $H$ be a finite simple graph. We write $\I(H)$ for the graph whose vertices are the independent sets of $H$, the empty set included, two of them being adjacent if they differ by exactly one vertex. A Hamilton path in $\I(H)$ is a list of all independent sets, without repetition, in which one vertex is added or removed at each step, that is, a Gray code; a Hamilton cycle is such a list that closes up.

There is an obvious obstruction. Each step changes the parity of the size, so $\I(H)$ is bipartite. The difference between the numbers of independent sets of even and of odd size is
\[
s(H)=\sum_{S}(-1)^{\abs S}=I(H;-1),
\]
where $S$ runs over the independent sets and $I(H;t)=\sum_St^{\abs S}$ is the independence polynomial. Hence
\begin{equation}\label{eq:necessary}
\text{Hamilton cycle in }\I(H)\ \Longrightarrow\ s(H)=0,\qquad
\text{Hamilton path in }\I(H)\ \Longrightarrow\ \abs{s(H)}\le1 .
\end{equation}
This is known: the bipartition by parity and its consequence are in Fatehi, Alikhani and Khalaf~\cite{FAK}. We say that $H$ \emph{satisfies the parity criterion} if both converse implications hold for $H$.

\begin{example}\label{ex:small}
For the path $P_4$ with vertices $1,2,3,4$ we have $s(P_4)=1-4+3=0$, and
\[
\emptyset,\ 2,\ 24,\ 4,\ 14,\ 1,\ 13,\ 3
\]
is a Hamilton cycle (Figure~\ref{fig:small}, left; we write $24$ for $\{2,4\}$). For the triangle, $s(K_3)=1-3=-2$, and there is no Hamilton path. Now add an isolated vertex $4$ to the triangle. Each independent set of $K_3$ can be completed by $4$ or not, so $s=0$. But if we remove $\emptyset$ and $4$ from $\I(K_3\sqcup K_1)$, three components remain (Figure~\ref{fig:small}, right), whereas a cycle falls into at most two pieces when two vertices are removed. So the parity condition is not sufficient for this graph with four vertices.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.15cm,y=0.85cm,
 v/.style={circle,fill=black,inner sep=1.6pt},w/.style={circle,draw,fill=white,inner sep=1.9pt},every label/.style={font=\footnotesize}]
\begin{scope}
\node[v,label=above:$\emptyset$] (0) at (1.5,2) {};
\node[w,label=left:$2$] (2) at (0,1) {};
\node[w,label=left:$4$] (4) at (1,1) {};
\node[w,label=right:$1$] (1) at (2,1) {};
\node[w,label=right:$3$] (3) at (3,1) {};
\node[v,label=below:$24$] (24) at (0,0) {};
\node[v,label=below:$14$] (14) at (1.5,0) {};
\node[v,label=below:$13$] (13) at (3,0) {};
\draw[gray!70] (0)--(4) (0)--(1);
\draw[very thick] (0)--(2)--(24)--(4)--(14)--(1)--(13)--(3)--(0);
\end{scope}
\begin{scope}[xshift=6.2cm]
\node[v,label=left:$\emptyset$] (e) at (0,1.8) {};
\node[w,label=right:$4$] (f) at (4,1.8) {};
\node[w,label=below:$1$] (a) at (0.2,0.6) {};
\node[v,label=below:$14$] (a4) at (1.2,0.6) {};
\node[w,label=below:$2$] (b) at (1.8,0.6) {};
\node[v,label=below:$24$] (b4) at (2.6,0.6) {};
\node[w,label=below:$3$] (c) at (3.2,0.6) {};
\node[v,label=below:$34$] (c4) at (4.1,0.6) {};
\draw (a)--(a4) (b)--(b4) (c)--(c4);
\draw[gray!70] (e)--(f) (e)--(a) (e)--(b) (e)--(c) (f)--(a4) (f)--(b4) (f)--(c4);
\end{scope}
\end{tikzpicture}
\caption{Left: $\I(P_4)$ and a Hamilton cycle. Right: $\I(K_3\sqcup K_1)$, balanced but without Hamilton cycle. Black vertices are the sets of even size.}\label{fig:small}
\end{figure}

There are larger exceptions. Let $H=hK_t\sqcup K_1$ be the disjoint union of an isolated vertex and $h\ge2$ cliques of size $t\ge2h$. Then $s(H)=0$. If we remove from $\I(H)$ the $2ht^{h-1}$ sets that avoid exactly one of the cliques, each choice of one vertex in every clique gives a component with two vertices, and $\emptyset$ is in another component. So more than $t^h\ge2ht^{h-1}$ components remain, and there is no Hamilton cycle. With $t=\Delta+1$ and $h=\lfloor t/2\rfloor$ this gives, for each $\Delta\ge3$, an exception of maximum degree $\Delta$ with about $\Delta^2/2$ vertices, and with $33$ vertices for $\Delta=7$.

We therefore fix a bound $\Delta$ on the maximum degree and ask: \emph{is the parity criterion satisfied by all sufficiently large graphs of maximum degree at most $\Delta$?}

\subsection{Results}
The answer is negative for large $\Delta$.

\begin{maintheorem}\label{thm:negative}
For every integer $m\ge300\,000$ there is a connected graph $H$ with $59m-4$ vertices and maximum degree at most $38$ such that $s(H)=0$ and every matching of $\I(H)$ leaves at least $\frac9{10}4^{6m-1}$ vertices of $\I(H)$ uncovered. In particular $\I(H)$ has no perfect matching, and no Hamilton path or cycle.
\end{maintheorem}

The number $300\,000$ is not optimal: our estimate gives the same conclusion for $m\ge258\,578$. The mechanism is already visible in an explicit graph with $114$ vertices, which can be treated by hand (Proposition~\ref{prop:explicit}).

\begin{maintheorem}\label{thm:positive}
There are a number $n_0$ and, for every $\Delta$, numbers $n_0(\Delta)$ and $e_0(\Delta)$ such that the following graphs satisfy the parity criterion:
\begin{enumerate}[label=\textup{(\roman*)}]
\item all graphs with at least $n_0$ vertices and maximum degree at most $7$;
\item for every $\Delta$, all bipartite graphs with at least $n_0(\Delta)$ vertices and maximum degree at most $\Delta$;
\item for every $\Delta$, the line graphs of all graphs with at least $e_0(\Delta)$ edges and maximum degree at most $\Delta$.
\end{enumerate}
\end{maintheorem}

By the examples above, $n_0\ge34$. Part (iii) says that the matchings of a large graph of bounded degree can be listed cyclically, adding or removing one edge at each step, if and only if $\sum_M(-1)^{\abs M}=0$, and linearly if and only if this sum is $0$ or $\pm1$. The graphs need not be connected.

All parts are cases of one statement. We write $H[R]$ for the subgraph induced by $R$.

\begin{maintheorem}\label{thm:criterion}
For all $\Delta,B\ge1$ and $\alpha>0$ there is $n_0=n_0(\Delta,B,\alpha)$ with the following property. Let $H$ be a graph with $n\ge n_0$ vertices and maximum degree at most $\Delta$. Suppose that $V(H)=A\sqcup R$, where
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\abs R\ge\alpha n$ and $H[R]$ has maximum degree at most $1$;
\item for every real function $f$ on the vertices of $\I(H[A])$ there is $c\in\R$ such that
\begin{equation}\label{eq:hypothesis}
\sum_X(f(X)-c)^2\le n^B\sum_{XX'}(f(X)-f(X'))^2,
\end{equation}
where $X$ runs over the vertices and $XX'$ over the edges of $\I(H[A])$.
\end{enumerate}
Then $H$ satisfies the parity criterion.
\end{maintheorem}

Condition (b) says that the random walk on the independent sets of $H[A]$ mixes in polynomial time; so mixing is needed only after the removal of a suitable set $R$. For a bipartite graph we take for $R$ the larger side, and $\I(H[A])$ is a hypercube. For maximum degree $7$ we choose $R$ such that $H[A]$ has maximum degree at most $5$. Table~\ref{tab:degrees} summarises the situation.

\begin{table}[ht]
\centering
\caption{Is the parity condition sufficient for large graphs?}\label{tab:degrees}
\small\begin{tabular}{@{}llll@{}}
\toprule
maximum degree & all graphs & bipartite graphs & line graphs (matchings)\\
\midrule
$\Delta\le7$ & sufficient & sufficient & sufficient\\
$8\le\Delta\le37$ & \textbf{open} & sufficient & sufficient\\
$\Delta\ge38$ & not sufficient & sufficient & sufficient\\
\bottomrule
\end{tabular}
\end{table}

\subsection{What is assumed}\label{sec:assumed}
\begin{itemize}
\item Theorem~\ref{thm:negative} and Proposition~\ref{prop:explicit} are proved here completely; the program \texttt{program/check.py} checks, in exact arithmetic, three inequalities between rational numbers used for Theorem~\ref{thm:negative}.
\item Theorems~\ref{thm:positive} and~\ref{thm:criterion} are proved here from one external result, the realization theorem of~\cite{Vin26} (Theorem~\ref{thm:real}). That paper is a preprint; its main theorem has been formally verified in Lean~4.
\item The threshold of Theorem~\ref{thm:real} is not explicit, hence neither are ours. The positive results say nothing about any specific graph.
\item Theorems~\ref{thm:positive} and~\ref{thm:criterion}, and a variant of Theorem~\ref{thm:negative}, without the explicit threshold and without the assertions on matchings, have been formally verified in Lean~4 (Section~\ref{sec:formal}).
\end{itemize}

\subsection{Related work}
\emph{Gray codes.} Curtis, Flagg and Hogben~\cite{CFH} discuss the Hamiltonicity of $\I(H)$ on examples. Cardinal, Herkenrath, M\"utze and Verciani~\cite{CHMV} list the independent sets of any graph by more general exchanges, and with one change at a time for empty graphs, paths, and cycles $C_n$ with $3\nmid n$; the last condition agrees with~\eqref{eq:necessary}, since $\abs{s(C_n)}$ is $2$ if $3\mid n$ and $1$ otherwise. For several families of partial cubes, Hamiltonicity is equivalent, up to small exceptions, to a parity condition on the order~\cite{HXX}. Many other Gray codes are described in~\cite{Mut}. We have not found a result like Theorem~\ref{thm:positive} in the literature; our search was not exhaustive.

\emph{The obstruction.} That a local imbalance may prevent a perfect matching is classical; Meigniez~\cite[Example~12]{Mei} describes a connected complex of Euler characteristic zero whose cells have no perfect matching for this reason. The bottleneck that we use comes from Dyer, Frieze and Jerrum~\cite[Section~2]{DFJ}: in a union of random perfect matchings between two sides, a first-moment computation shows that few independent sets are equally distributed between the sides. Our construction inflates such a graph by cliques. What we add is the control of the signs, by private vertices which cancel all contributions but two. In~\cite{DFJ} it is deduced that, for each $\Delta\ge6$, local Markov chains are exponentially slow on some bipartite graphs of maximum degree $\Delta$; by Theorem~\ref{thm:positive}(ii) this does not affect the parity criterion.

\emph{Mixing.} The inequalities~\eqref{eq:hypothesis} that we need are known up to the exponents, and we include short proofs. For (iii) we use canonical paths. The method, and its application to matchings, are due to Jerrum and Sinclair~\cite{JS}. It was extended to the independent sets of claw-free graphs by Matthews~\cite{Mat}, and to those of graphs of bounded bipartite pathwidth by Dyer, Greenhill and M\"uller~\cite{DGM}, where the history is described; Lemma~\ref{lem:canonical} is contained in~\cite{DGM} up to the constants. For (i) we use the spectral independence of Anari, Liu and Oveis Gharan~\cite{ALO}, in the form given to it by Chen, Liu and Vigoda~\cite{CLVa}. These authors prove much more: for the optimal mixing time see~\cite{CLV}.

\emph{Organisation and conventions.} Sections~\ref{sec:obstruction} and~\ref{sec:family} contain the negative results and can be read independently. Theorem~\ref{thm:criterion} is proved in Sections~\ref{sec:tools} to~\ref{sec:proof}, and Theorem~\ref{thm:positive} is deduced from it in Section~\ref{sec:applications}. Logarithms are natural, except $\log_2$. We write $N(v)$ for the set of neighbours of $v$ in $H$, and $N(S)=\bigcup_{v\in S}N(v)$, $\chi(S)=(-1)^{\abs S}$ for a set $S$ of vertices.

\section{The ideas}\label{sec:ideas}

\subsection*{Why parity may fail}
Let $\A$ be a family of independent sets and $D(\A)=\sum_{S\in\A}\chi(S)$ its imbalance. In a perfect matching of $\I(H)$ the pairs inside $\A$ cancel, so at least $\abs{D(\A)}$ members of $\A$ have distinct partners in the outer boundary of $\A$. So an imbalance larger than the boundary forbids perfect matchings, even if the total imbalance is zero.

We take groups of vertices, each with a left and a right side, and join sides of different groups in a random-like way, so that few independent sets use the left side of many groups and the right side of many others. The family $\A$ consists of the sets which use more left sides than right sides; its boundary consists of ties. To compute the imbalance we give some groups a \emph{private} vertex, which is available exactly when the group is otherwise unused. Adding or removing it only changes the parity, so all configurations in which such a group is unused cancel. The others use only left sides or only right sides, and give two opposite contributions, exponentially larger than the boundary.

\subsection*{Why parity suffices when a set $R$ can be removed}
The realization theorem gives a Hamilton cycle if we find a symmetric weight on the edges, with sum exactly $1$ at each vertex, small entries, and a gap that may be polynomially small. On all of $\I(H)$ the gap may be exponentially small.

\emph{Blocks.} Write an independent set as $X\cup Y$ with $X\subseteq A$, $Y\subseteq R$. For fixed $X$ the possible $Y$ form a product of small graphs, the block of $X$: an available isolated vertex $r$ of $H[R]$ gives an edge $\emptyset - r$, with signed sum $1-1=0$, and an available edge $rr'$ gives a path $r-\emptyset-r'$, with signed sum $1-2=-1$.

\emph{Truncation.} The slow mixing comes from the very different sizes of the blocks. We freeze, in each large block, all but a small linear number of factors at $\emptyset$. If a factor with signed sum $0$ is kept, the signed sum of the block remains $0$; if there is none, we freeze an even number of factors with signed sum $-1$, and the signed sum does not change either. So \emph{the truncated family has the same signed sum as $\I(H)$, although it may be exponentially smaller.} Its blocks have sizes about $2^{\min(w(X),\theta)}$, where $w(X)$ is the logarithm of the size of the full block, and $\theta=\gamma n$ for a small constant $\gamma$. With such weights the walk on the sets $X$ mixes in polynomial time (Section~\ref{sec:mixing}): small blocks are left quickly, and the others have the same weight.

\emph{Weights.} We draw about $\sqrt n$ random vertices of $H$ and use them to match most sets of the truncated family in pairs, by a rule that treats the two members of a pair in the same way. The probability that two given sets are matched is a symmetric weight, at most of order $n^{-1/2}$, and its sum at each vertex is $1$ up to an error $\e^{-c\sqrt n}$, much smaller than the gap; so the error can be corrected (Section~\ref{sec:weights}). Large blocks are connected with the others by a few horizontal edges only.

\emph{Reinsertion.} The missing copies in each block are attached to a Hamilton cycle of the truncated family one after the other, by exchanges along squares (Section~\ref{sec:proof}). If $\abs{s(H)}=1$, we first restore the balance by an artificial vertex; a Hamilton cycle through it is a Hamilton path of the family.

\section{A local obstruction, and an explicit graph}\label{sec:obstruction}

\subsection{Signed Hall condition}
For a family $\A$ of independent sets of $H$ let $D(\A)=\sum_{S\in\A}\chi(S)$, and let $\partial\A$ be the set of the independent sets that are not in $\A$ but are adjacent in $\I(H)$ to a member of $\A$.

\begin{lemma}\label{lem:hall}
Every matching of $\I(H)$ leaves at least $\abs{D(\A)}-\abs{\partial\A}$ members of $\A$ uncovered.
\end{lemma}

\begin{proof}
The two ends of an edge have opposite signs. So the members of $\A$ that are not matched inside $\A$ have total sign $D(\A)$, and there are at least $\abs{D(\A)}$ of them. Those which are covered have distinct partners in $\partial\A$.
\end{proof}

\subsection{The construction}\label{sec:construction}
Let $m\ge2$. We take $m$ groups of type $A$, numbered by $\Z/m$, and $5m$ groups of type $B$. Each group $g$ has a \emph{left side} $L_g$ and a \emph{right side} $R_g$.
\begin{itemize}
\item A group of type $B$ is a clique with ten vertices, $\abs{L_g}=\abs{R_g}=5$.
\item A group of type $A$ other than the group $0$ is a clique with nine vertices: $\abs{L_g}=\abs{R_g}=4$, and a \emph{private} vertex $o_g$.
\item The group $0$ of type $A$ is a triangle $\{l,r,o_0\}$ with $L_0=\{l\}$, $R_0=\{r\}$, together with two vertices $p,p'$ which are adjacent to each other and to $r$.
\end{itemize}
An \emph{arrow} $g\to h$ between two groups means that all vertices of $L_g$ are joined to all vertices of $R_h$. An arrow $g\to g$ adds nothing. We take the following arrows.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $g\to\rho(g)$ for the groups of type $A$, where $\rho$ is a cyclic permutation of all of them.
\item Five arrows from each group of type $A$ to groups of type $B$, such that each group of type $B$ receives exactly one; and one arrow from each group of type $B$ to a group of type $A$, such that each group of type $A$ receives exactly five.
\item $g\to\pi_i(g)$ for the groups of type $B$, where $\pi_1,\dots,\pi_5$ are permutations of them.
\end{enumerate}
Finally, choose a bijection $\beta$ from $\Z/m\times\{1,2,3,4\}$ to itself. Number the vertices of the left side of each group of type $A$ by $1,2,3,4$, and similarly for the right sides; in the group $0$ only the vertices $l$ and $r$, with number $1$, exist. Join the left vertex $(g,i)$ to the right vertex $\beta(g,i)$ whenever both exist. Edges that are obtained several times are counted once. Let $H$ be the resulting graph.

For an independent set $S$ of $H$ let $\mathbf X(S)$ and $\mathbf Y(S)$ be the sets of groups whose left, respectively right, side meets $S$. Since $L_g\cup R_g$ is a clique, these two sets are disjoint and each side contains at most one element of $S$. Let
\[
\A=\{S:\abs{\mathbf X(S)}>\abs{\mathbf Y(S)}\},\qquad \ZZ=\{S:\abs{\mathbf X(S)}=\abs{\mathbf Y(S)}\}.
\]

\begin{lemma}\label{lem:construction}
For any choice of the data, $H$ is connected, has $59m-4$ vertices and maximum degree at most $38$. Moreover $s(H)=0$, $\abs{D(\A)}=4^{6m-1}$ and $\partial\A\subseteq\ZZ$. Hence every matching of $\I(H)$ leaves at least $4^{6m-1}-\abs\ZZ$ vertices uncovered.
\end{lemma}

\begin{proof}
There are $9(m-1)+5+10\cdot5m=59m-4$ vertices. A vertex of a side of an ordinary group of type $A$ has at most $8$ neighbours in its group, $4$ by (1), $5\cdot5$ by (2) and $1$ by $\beta$, in total $38$. A vertex of a side of a group of type $B$ has $9$ neighbours in its group, at most $4$ by (2) and $5\cdot5$ by (3), in total $38$. The vertex $l$ has at most $2+4+25+1$ neighbours and $r$ has at most $4+4+25+1$; private vertices have at most $8$, and $p,p'$ have $2$. Each group is connected, the groups of type $A$ are connected with each other by (1), and each group of type $B$ is connected to one of them by (2).

Consider the independent sets $S$ for which some group $g$ of type $A$ is not in $\mathbf X(S)\cup\mathbf Y(S)$. For the first such $g$, exchange $S$ and $S\bigtriangleup\{o_g\}$. This is possible since the neighbours of $o_g$ are the vertices of $L_g\cup R_g$, and it changes neither $\mathbf X(S)$ nor $\mathbf Y(S)$. So the contributions of these $S$ to $s(H)$ and to $D(\A)$ cancel.

Let now $S$ be such that every group of type $A$ is in $\mathbf X(S)\cup\mathbf Y(S)$. If $g\in\mathbf X(S)$ and $g\to h$, then $h\notin\mathbf Y(S)$. By (1), if one group of type $A$ is in $\mathbf X(S)$ then all are.

\emph{All groups of type $A$ are in $\mathbf X(S)$.} By (2) no group of type $B$ is in $\mathbf Y(S)$. All constraints coming from the arrows and from $\beta$ are then satisfied, because no right side is used. The signed sum over the choices is a product over the groups. An ordinary group of type $A$ contributes $-4$, and a group of type $B$, which is empty or used on the left, contributes $1-5=-4$. In the group $0$ the vertex $l$ is chosen, and $p,p'$ are free to be used, one at most: it contributes $-(1-2)=1$. The total is $(-4)^{6m-1}$, and all these $S$ are in $\A$.

\emph{All groups of type $A$ are in $\mathbf Y(S)$.} Similarly no group of type $B$ is in $\mathbf X(S)$. The contributions are $-4$ for the ordinary groups of type $A$ and for the groups of type $B$, and $-1$ for the group $0$, because $p$ and $p'$ are neighbours of $r$. The total is $-(-4)^{6m-1}$, and none of these $S$ is in $\A$.

So $s(H)=0$ and $D(\A)=(-4)^{6m-1}$. When a vertex is added or removed, $\abs{\mathbf X(S)}-\abs{\mathbf Y(S)}$ changes by at most $1$, so $\partial\A\subseteq\ZZ$. The last assertion is Lemma~\ref{lem:hall}.
\end{proof}

\subsection{A graph with 114 vertices}\label{sec:explicit}
Let $m=2$. Then $\rho$ exchanges the groups $0$ and $1$ of type $A$. Number the groups of type $B$ by $\Z/10$. The groups $0,\dots,4$ of type $B$ receive their arrow from the group $0$ of type $A$ and send one to it; the groups $5,\dots,9$ do the same with the group $1$. Let $\pi_c(i)=i+c$ for $1\le c\le5$. The bijection $\beta$ plays no role, since all left vertices of type $A$ are already joined to all right vertices of type $A$. This defines a graph $H_{114}$ with $114$ vertices.

\begin{proposition}\label{prop:explicit}
The graph $H_{114}$ is connected, has maximum degree $38$, and satisfies $s(H_{114})=0$. Every matching of $\I(H_{114})$ leaves more than $1.7\cdot10^6$ vertices uncovered. In particular $\I(H_{114})$ has no Hamilton path.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:construction} it remains to see that the degree $38$ is attained, which is the case for the left vertices of the group $5$ of type $B$ ($9+4+25$), and that $\abs\ZZ\le4^{11}-1.7\cdot10^6$, where $4^{11}=4\,194\,304$.

Let $P$ and $Q$ be the sets of the groups of type $B$ in $\mathbf X(S)$ and $\mathbf Y(S)$. For $i\in P$ and $j\in Q$ the arrows give $j-i\notin\{0,1,\dots,5\}$, that is, $i-j\in\{1,2,3,4\}$. Let $N_{k,l}$ be the number of pairs $(P,Q)$ of subsets of $\Z/10$ with $\abs P=k$, $\abs Q=l$ that satisfy this. If $k,l\ge1$, then $P$ lies in an interval of four consecutive residues. Let $P$ have first element $i_0$ and last element $i_0+d$, $0\le d\le3$. The possible elements of $Q$ are $i_0+d-4,\dots,i_0-1$; there are $4-d$ of them. Hence
\[
N_{1,1}=10\cdot4=40,\quad N_{1,2}=10\tbinom42=60,\quad N_{2,2}=10\bigl(\tbinom32+\tbinom22\bigr)=40,\quad N_{2,3}=10\tbinom33=10 .
\]
Moreover $N_{0,0}=1$ and $N_{0,1}=10$. If $\abs P\ge3$ then $d\ge2$ and $\abs Q\le2$, so the other $N_{k,k}$ and $N_{k,k+1}$ vanish. The map $i\mapsto-i$ gives $N_{l,k}=N_{k,l}$.

We now count $\ZZ$ according to the two groups of type $A$. By (1) they are not used on opposite sides. If both are used on the left, then no group of type $B$ is used on the right, by (2), and $S\notin\ZZ$; similarly on the right.

If both are unused, there are $6\cdot2=12$ choices in them ($o_0$ or not, and three choices for $p,p'$; $o_1$ or not), and $\abs P=\abs Q$. This gives
\[
12\,(1+40\cdot5^2+40\cdot5^4)=312\,012
\]
sets. If exactly one is used, on the left, there are $3\cdot2+4\cdot6=30$ choices in them, and $\abs Q=\abs P+1$. If exactly one is used, on the right, there are $1\cdot2+4\cdot6=26$ choices, and $\abs P=\abs Q+1$. If we neglect the arrows between the two types, this gives at most
\[
(30+26)(10\cdot5+60\cdot5^3+10\cdot5^5)=56\cdot38\,800=2\,172\,800
\]
sets. So $\abs\ZZ\le2\,484\,812$, and $4^{11}-\abs\ZZ\ge1\,709\,492$. Finally, since $s(H_{114})=0$, the graph $\I(H_{114})$ has an even number of vertices, and a Hamilton path would contain a perfect matching.
\end{proof}

The program \texttt{program/check.py} builds $H_{114}$ and counts its independent sets by the recursion on the presence of a vertex, without using the structure. It finds $5\,812\,183\,284$ independent sets, $s(H_{114})=0$, $D(\A)=-4^{11}$ and $\abs\ZZ=978\,412$. Our subject is large graphs; we now show that suitable data exist for all large $m$.

\section{Arbitrarily large graphs: proof of Theorem~\ref{thm:negative}}\label{sec:family}

We choose the data of Section~\ref{sec:construction} at random: $\rho$ uniform among the cyclic permutations of the $m$ groups of type $A$; the arrows from $A$ to $B$ given by a uniform bijection from $\{\text{groups of type }A\}\times\{1,\dots,5\}$ to the groups of type $B$, and those from $B$ to $A$ by an independent bijection of the same kind; $\pi_1,\dots,\pi_5$ and $\beta$ uniform; all independent. By Lemma~\ref{lem:construction} it suffices to prove the following.

\begin{proposition}\label{prop:firstmoment}
For all $m\ge2$,
\[
\E\abs\ZZ\le12\,m(m+1)^3(5m+1)^8(4m+1)\Bigl(\frac{9993}{10000}\Bigr)^m\,4^{6m-1}.
\]
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:negative} from Proposition~\ref{prop:firstmoment}]
Let $m\ge300\,000$. The factor of $4^{6m-1}$ in the proposition is less than $\frac1{10}$ for $m=300\,000$: its logarithm is less than $180.8-210.0<-29$. It decreases for $m\ge300\,000$, since the logarithmic derivative of the polynomial is at most $13/m<5\cdot10^{-5}$, whereas $\log(10000/9993)>7\cdot10^{-4}$. So for some choice of the data $\abs\ZZ<\frac1{10}4^{6m-1}$, and Lemma~\ref{lem:construction} applies. As in Section~\ref{sec:explicit}, $s(H)=0$ implies that a Hamilton path would contain a perfect matching.
\end{proof}

\subsection{The first moment}
Let $L(v)=v\log v$ for $v>0$ and $L(0)=0$. For $x,y\ge0$ with $x+y\le1$ put
\[
\begin{split}
Q_{t,h}(x,y)&=-L(x)-L(y)-L(1-x-y)+(x+y)\log t+(1-x-y)\log h,\\
J_0(x,y)&=L(1-x)+L(1-y)-L(1-x-y).
\end{split}
\]
We use the standard bounds: a multinomial coefficient $\binom{N}{xN,\,yN,\,(1-x-y)N}$ is at most $\exp N(-L(x)-L(y)-L(1-x-y))$, and $\binom{N}{k}\ge\exp(-NL(k/N)-NL(1-k/N))/(N+1)$. Consequently, if $\sigma$ is a uniform bijection between two sets of size $N$, and $P$, $Q$ are subsets of the source and of the target of sizes $xN$ and $yN$, then
\begin{equation}\label{eq:avoid}
\PP(\sigma(P)\cap Q=\emptyset)=\binom{N-yN}{xN}\Big/\binom N{xN}\le(N+1)\,\e^{N J_0(x,y)},
\end{equation}
and the probability is $0$ if $x+y>1$.

First we replace $H$ by the graph $\widehat H$ in which the group $0$ of type $A$ is an ordinary one, with the same data. Every $S\in\ZZ$ gives an independent set of $\widehat H$ with the same $\mathbf X,\mathbf Y$: replace $l$ and $r$ by the left and right vertices of number $1$, keep $o_0$, and forget $p,p'$. Each set is obtained at most three times. So $\abs\ZZ\le3\abs{\widehat\ZZ}$, where $\widehat\ZZ$ is defined for $\widehat H$ as $\ZZ$ for $H$.

Let $xm,ym$ be the numbers of groups of type $A$ used on the left and on the right, and $5pm,5qm$ those for the type $B$. On $\widehat\ZZ$,
\begin{equation}\label{eq:tie}
x-y+5(p-q)=0 .
\end{equation}
For given $(x,y,p,q)$, the number of ways to choose the groups and the vertices in them (there are $2$ choices in an unused group of type $A$, one in an unused group of type $B$) is at most $\exp\bigl(mQ_{4,2}(x,y)+5mQ_{5,1}(p,q)\bigr)$. The probability that the constraints between the groups are satisfied is a product, by independence.
\begin{itemize}
\item For $\rho$: the cyclic permutations are a fraction $1/m$ of all permutations, so the probability is at most $m$ times that for a uniform permutation, hence at most $m(m+1)\e^{mJ_0(x,y)}$.
\item For the arrows from $A$ to $B$: the $xm$ groups send $5xm$ arrows, which must avoid $5qm$ groups of type $B$; \eqref{eq:avoid} with $N=5m$ gives $(5m+1)\e^{5mJ_0(x,q)}$. For those from $B$ to $A$ we get $(5m+1)\e^{5mJ_0(p,y)}$.
\item For $\pi_1,\dots,\pi_5$: $(5m+1)^5\e^{25mJ_0(p,q)}$.
\item For $\beta$: $xm$ left vertices must avoid $ym$ right vertices among $4m$, which gives $(4m+1)\e^{4mJ_0(x/4,y/4)}$.
\end{itemize}
By \eqref{eq:tie}, $q$ is determined by $x,y,p$, so there are at most $(m+1)^2(5m+1)$ quadruples. Hence
\[
\E\abs\ZZ\le 3m(m+1)^3(5m+1)^8(4m+1)\,\e^{m\max F}\,4^{6m},
\]
where
\begin{equation}\label{eq:F}
\begin{split}
F(x,y,p,q)={}&Q_{4,2}(x,y)+5Q_{5,1}(p,q)-6\log4\\
&+J_0(x,y)+5J_0(x,q)+5J_0(p,y)+25J_0(p,q)+4J_0(\tfrac x4,\tfrac y4),
\end{split}
\end{equation}
and the maximum is over the compact set of the nonnegative $(x,y,p,q)$ which satisfy \eqref{eq:tie} and $x+y,\ p+q,\ x+q,\ p+y\le1$. Proposition~\ref{prop:firstmoment} follows if we show that
\begin{equation}\label{eq:goal}
\max F<\log\frac{9993}{10000}.
\end{equation}

\subsection{Reduction to two variables}
By \eqref{eq:tie} we can write
\[
x=z+b,\quad y=z-b,\quad p=u-\tfrac b5,\quad q=u+\tfrac b5 .
\]
Then $0\le z,u\le\frac12$, and $x+q\le1$, $p+y\le1$ mean that $\frac65\abs b\le1-z-u$. Let $G(z,u)=F(z,z,u,u)$. For $\abs v\le s$ put
\[
J(s,v)=L(s+v)+L(s-v)-2L(s)=\sum_{k\ge1}\frac{v^{2k}}{k(2k-1)s^{2k-1}}
\]
(and $J(0,0)=0$). The expansion shows that $J\ge0$, that $J$ is nonincreasing in $s$, and that
\begin{equation}\label{eq:J}
J(s,cv)\le c^2J(s,v)\ \ (\abs c\le1),\qquad J(s,cv)\ge c^2J(s,v)\ \ (\abs c\ge1,\ \abs{cv}\le s).
\end{equation}

\begin{lemma}\label{lem:reduction}
$F(x,y,p,q)\le G(z,u)$.
\end{lemma}

\begin{proof}
The terms of $F$ that depend only on $x+y$ or on $p+q$ are unchanged. Moreover $1-x-q=(1-z-u)-\frac65b$ and $1-p-y=(1-z-u)+\frac65b$. Collecting terms,
\[
\begin{split}
F-G={}&-J(z,b)-5J(u,\tfrac b5)+6J(1-z,b)+30J(1-u,\tfrac b5)\\
&+4J(1-\tfrac z4,\tfrac b4)-5J(1-z-u,\tfrac65b).
\end{split}
\]
Since $z\le1-z$ and $u\le1-u$, the first two terms are at most $-J(1-z,b)$ and $-5J(1-u,\frac b5)$. Put $s=1-z-u$ and $J=J(s,b)$, which is defined since $\abs b\le\frac56s$. As $s$ is at most $1-z$, $1-u$ and $1-\frac z4$, \eqref{eq:J} gives
\[
F-G\le5J+\tfrac{25}{25}J+\tfrac4{16}J-5\cdot\tfrac{36}{25}J=-\tfrac{19}{20}J\le0.\qedhere
\]
\end{proof}

\subsection{A rational certificate}
Collecting terms in \eqref{eq:F},
\[
\begin{split}
G(z,u)={}&-2L(z)+12L(1-z)-2L(1-2z)-10L(u)+60L(1-u)-30L(1-2u)\\
&-10L(1-z-u)+8L(1-\tfrac z4)-4L(1-\tfrac z2)\\
&+4z\log2+(1-2z)\log2+10u\log5-12\log2 .
\end{split}
\]

\begin{lemma}\label{lem:concave}
$G$ is concave on $[0,\frac12]^2$.
\end{lemma}

\begin{proof}
By continuity we may consider the interior. Since $L''(v)=1/v$, the term $-10L(1-z-u)$ contributes a negative semidefinite matrix to the Hessian. The terms in $1-\frac z4$ and $1-\frac z2$ contribute to $G_{zz}$ the quantity $\frac1{2(1-z/4)}-\frac1{1-z/2}<0$. What remains is diagonal, with entries
\[
-\frac2z+\frac{12}{1-z}-\frac8{1-2z}=\frac{-2+10z-20z^2}{z(1-z)(1-2z)},\qquad
5\Bigl(-\frac2u+\frac{12}{1-u}-\frac{24}{1-2u}\Bigr)=\frac{5(-2-6u-4u^2)}{u(1-u)(1-2u)} .
\]
Both are negative; the first numerator has discriminant $100-160<0$.
\end{proof}

\begin{lemma}\label{lem:certificate}
At $z_0=\frac{55}{327}$, $u_0=\frac{64}{255}$ we have $G_z<0$, $G_u<0$ and $G-z_0G_z-u_0G_u<\log\frac{9993}{10000}$.
\end{lemma}

\begin{proof}
We have $L'(v)=\log v+1$, and $L(v)-(v-c)L'(v)=c\log v-v+c$. The constants and linear terms cancel, and we find
\[
\e^{G_z/2}=\frac{2(1-2z)^2(1-z-u)^5(1-\frac z2)}{z(1-z)^6(1-\frac z4)},\qquad
\e^{G_u/10}=\frac{5(1-2u)^6(1-z-u)}{u(1-u)^6},
\]
\[
\e^{G-zG_z-uG_u}=\frac{2\,(1-z)^{12}(1-u)^{60}(1-\frac z4)^8}{4^6(1-2z)^2(1-2u)^{30}(1-z-u)^{10}(1-\frac z2)^4}.
\]
At $(z_0,u_0)$ these are rational numbers. The program \texttt{program/check.py} verifies in exact arithmetic that they are less than $1$, $1$ and $\frac{9993}{10000}$; rounded values are $0.99917$, $0.9999926$ and $0.999288$.
\end{proof}

\begin{proof}[End of the proof of Proposition~\ref{prop:firstmoment}]
By concavity, for $(z,u)\in[0,\frac12]^2$,
\[
G(z,u)\le G(z_0,u_0)+(z-z_0)G_z(z_0,u_0)+(u-u_0)G_u(z_0,u_0)\le(G-z_0G_z-u_0G_u)(z_0,u_0),
\]
since $z,u\ge0$ and the two derivatives are negative. With Lemma~\ref{lem:reduction} this proves \eqref{eq:goal}.
\end{proof}

\section{The realization theorem}\label{sec:tools}

This section contains the only result that we use from \cite{Vin26}. Norms of matrices are Euclidean operator norms, and $W_{S,T}$ is the submatrix of $W$ with rows $S$ and columns $T$. Fix real numbers $0<a<1$ and $B',D\ge1$, and a function $\nloc\colon\mathbb N\to\mathbb N$.

\begin{definition}[{\cite[Definition~1.1]{Vin26}}]\label{def:admissible}
A nonnegative matrix $W$ indexed by a finite set $V$ is \emph{admissible at scale $n$}, for the parameters $a,B',D,\nloc$, if the following hold.
\begin{enumerate}[label=\textup{(H\arabic*)}]
\item\label{H1} $W$ is doubly stochastic, its diagonal vanishes, and $\log\abs V\le n^D$.
\item\label{H2} $V$ is the disjoint union of $r\le n^D$ classes $V_0,\dots,V_{r-1}$ of equal size, and $W_{xy}>0$ with $x\in V_i$ implies $y\in V_{i+1}$, indices modulo $r$.
\item\label{H3} For every $i$, the second largest singular value of the block $V_i\times V_{i+1}$ of $W$ is at most $1-n^{-B'}$.
\item\label{H4} Every nonzero entry of $W$ is at least $n^{-D}$.
\item\label{H5} If $K\in\mathbb N$, $n\ge\nloc(K)$ and $S,T\subseteq V$ have at most $n^K$ elements, then $\norm{W_{S,T}}\le n^{-a}$.
\end{enumerate}
\end{definition}

For $K=0$, condition \ref{H5} follows from the case $K=1$ if $\nloc(0)\ge\nloc(1)$; so we only check it for $K\ge1$.

\begin{theorem}[{\cite[Theorem~1.3(i)]{Vin26}}]\label{thm:real}
For all $a,B',D$ and $\nloc$ there is a scale $n_0$ such that the following holds. If $n\ge n_0$ and $W$ is admissible at scale $n$, there is a random cyclic permutation $\sigma$ of $V$ such that $\PP(\sigma(x)=y)=W_{xy}$ for all $x,y\in V$.
\end{theorem}

In particular there is a cyclic permutation $\sigma$ of $V$ with $W_{x,\sigma(x)}>0$ for all $x$. We only need this consequence, for symmetric matrices and $r=2$; it then gives a Hamilton cycle of the graph formed by the pairs $xy$ with $W_{xy}>0$, as soon as $\abs V\ge3$.

\begin{lemma}\label{lem:two}
Let $W$ be a symmetric nonnegative matrix on $V=V_0\sqcup V_1$ with row sums $1$ and with $W_{xy}=0$ if $x,y$ are in the same class. Then $\abs{V_0}=\abs{V_1}$. If moreover for every $f\colon V\to\R$ there is $c\in\R$ with
\begin{equation}\label{eq:poincare}
n^{-B'}\sum_{x\in V}(f(x)-c)^2\le\frac12\sum_{x,y\in V}W_{xy}(f(x)-f(y))^2,
\end{equation}
then \ref{H3} holds with $r=2$.
\end{lemma}

\begin{proof}
Both $\abs{V_0}$ and $\abs{V_1}$ are equal to $\sum_{x\in V_0,y\in V_1}W_{xy}$. Let $M$ be the block $V_0\times V_1$; the other block is its transpose. Constant functions form a pair of singular vectors of $M$ for the largest singular value $1$. So for the second one, $\sigma_2$, there are unit vectors $g$ on $V_0$ and $h$ on $V_1$, each of sum zero, with $\ip g{Mh}=\sigma_2$. Let $f$ be $g$ on $V_0$ and $h$ on $V_1$. The right side of \eqref{eq:poincare} is $\sum_{x\in V_0,y\in V_1}M_{xy}(g(x)-h(y))^2=2-2\sigma_2$, and the left side is at least $2n^{-B'}$, since $f$ has sum zero.
\end{proof}

\begin{lemma}\label{lem:norm}
Let $W$ be a symmetric nonnegative matrix whose nonzero entries correspond to edges of a hypercube, with entries at most $\mu>0$ and row sums at most $1$. If $\abs S+\abs T\le Q$ with $Q\ge2$, then $\norm{W_{S,T}}\le4\sqrt{\mu\log_2Q}$.
\end{lemma}

\begin{proof}
Every nonempty finite set $U$ of vertices of a hypercube has an element with at most $\log_2\abs U$ neighbours in $U$. This is clear if $\abs U=1$. Otherwise some coordinate is not constant on $U$, and one of the two parts that it defines, $U'$, has at most $\abs U/2$ elements. By induction some $v\in U'$ has at most $\log_2\abs U-1$ neighbours in $U'$, and it has at most one in $U\sm U'$.

Let $U=S\cup T$ and $q=\log_2Q\ge1$. Remove the elements of $U$ one at a time such that each has at most $q$ neighbours among the remaining ones, and orient each edge in $U$ from the vertex removed first. For $h\colon U\to[0,\infty)$ and $\lambda=(\mu q)^{-1/2}$,
\[
\sum_{x,y\in U}W_{xy}h(x)h(y)\le\sum_{x\to y}W_{xy}\bigl(\lambda h(x)^2+\lambda^{-1}h(y)^2\bigr)\le(\lambda\mu q+\lambda^{-1})\norm h^2=2\sqrt{\mu q}\,\norm h^2 .
\]
For unit vectors $f$ on $S$ and $g$ on $T$ apply this to $h=(f^2+g^2)^{1/2}$, for which $\norm h^2=2$.
\end{proof}

\section{Truncation without change of parity}\label{sec:truncation}

From here to the end of Section~\ref{sec:proof}, $H,A,R,\Delta,B,\alpha$ are as in Theorem~\ref{thm:criterion}; we may assume that $B$ is an integer. We write $\X$ for the set of the independent sets of $H$ contained in $A$, and $X\sim X'$ if $X,X'\in\X$ differ by one vertex. The phrase ``for $n$ large'' means: for $n$ larger than a number which depends only on the parameters fixed so far. The parameters are fixed in this order: $\Delta,B,\alpha$; then $\gamma\in(0,1)$ in Lemma~\ref{lem:mixing}, depending on $\Delta,\alpha$; then $B_1=B+4$ and $k=B_1+5$. Letters $C,K$ denote constants which depend only on these parameters. Let $\theta=\gamma n$.

\subsection{Blocks}
Let $C_1,\dots,C_\ell$ be the components of $H[R]$, in a fixed order. Each is a vertex or an edge. For $X\in\X$ let $U_i(X)=C_i\sm N(X)$ be the set of the available vertices of $C_i$, and let $F_i(X)=\I(H[U_i(X)])$. According to $\abs{U_i(X)}=0,1,2$, the graph $F_i(X)$ is a single vertex, an edge $\emptyset-\{r\}$, or a path $\{r\}-\emptyset-\{r'\}$. We say that $i$ is \emph{inactive}, \emph{single} or \emph{double} at $X$; it is \emph{active} if it is single or double. The signed sum of $F_i(X)$ is $1$, $0$, $-1$ respectively. Let
\[
b(X)=\sum_i\abs{U_i(X)},\qquad w(X)=\sum_i\log_2\abs{F_i(X)} .
\]
Since $\log_2\abs{F_i(X)}$ is $0$, $1$, $\log_23$ in the three cases,
\begin{equation}\label{eq:wb}
w(X)\le b(X)\le2w(X)\le2n,\qquad\text{at least }\tfrac12w(X)\text{ indices are active at }X .
\end{equation}
The independent sets $X\cup Y$ of $H$ with $Y\subseteq R$ correspond to the elements $Y$ of $\prod_iF_i(X)$ (we identify a family of sets with its union). This is the \emph{block} of $X$. Its moves are called \emph{vertical}, and the moves which change $X$ are called \emph{horizontal}.

If $X\sim X'$, the availability changes for at most $\Delta$ vertices of $R$, so at most $\Delta$ indices change. When one vertex becomes available or unavailable, $w$ changes by $1$ or $\log_2\frac32$. Hence
\begin{equation}\label{eq:wstep}
\abs{w(X)-w(X')}\le\Delta\qquad(X\sim X').
\end{equation}

\subsection{The kept factors}
We define a set $\cK(X)$ of active indices. If $w(X)<\theta$, we say that $X$ is \emph{small}, and $\cK(X)$ consists of all active indices. If $w(X)\ge\theta$, we say that $X$ is \emph{large}. Then let $\cK^0(X)$ be the shortest initial segment of the list of active indices with $\prod_{i\in \cK^0(X)}\abs{F_i(X)}\ge2^\theta$, and let $\cK(X)$ be obtained from $\cK^0(X)$ as follows.
\begin{itemize}
\item If some index is single at $X$ but none in $\cK^0(X)$ is, add the first single index.
\item If no index is single at $X$ and the number of active indices outside $\cK^0(X)$ is odd, add the first of them.
\end{itemize}
Let $F_X=\prod_{i\in \cK(X)}F_i(X)$, considered as a family of subsets $Y$ of $R$, so that the omitted factors are frozen at $\emptyset$. The \emph{truncated family} is $\Gamma=\{X\cup Y:X\in\X,\ Y\in F_X\}$.

\begin{lemma}\label{lem:trunc}
The truncated family has the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\sum_{S\in\Gamma}\chi(S)=s(H)$.
\item $2^{\min(w(X),\theta)}\le\abs{F_X}\le9\cdot2^{\min(w(X),\theta)}$ for all $X\in\X$.
\item If $X$ is large and no index is single at $X$, the number of omitted active indices is even.
\item If $X\sim X'$, at most $3\Delta+3$ indices $i\in \cK(X)\cup \cK(X')$ fail to satisfy: $i\in \cK(X)\cap \cK(X')$ and $U_i(X)=U_i(X')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(c) holds by construction. For (a), it suffices that $F_X$ and the block of $X$ have the same signed sum. If some index is single at $X$, then one is in $\cK(X)$ and both sums are $0$. Otherwise all active indices are double, the two sums are $(-1)^{\abs{\cK(X)}}$ and $(-1)^{h}$, where $h$ is the number of active indices, and $h-\abs{\cK(X)}$ is even. (b) is clear if $X$ is small. If $X$ is large, the product over $\cK^0(X)$ is less than $3\cdot2^\theta$ by minimality, and at most one factor is added.

(d) We may assume $X'=X\cup\{v\}$. Then $U_i(X')\subseteq U_i(X)$ for all $i$, with equality except for at most $\Delta$ indices. If $X$ is small, so is $X'$, and only these indices count. Let $X$ be large, and let $i_0$ be the last element of $\cK^0(X)$. Let $K'=\cK^0(X')$ if $X'$ is large, and $K'=\cK(X')$ otherwise. In both cases $K'$ contains the indices $i\le i_0$ that are active at $X'$, because the product of the $\abs{F_i(X')}$ over the $i<i_0$ is less than $2^\theta$, and if $X'$ is small then $K'$ contains all active indices. So all elements of $\cK^0(X)\sm K'$ are indices that have changed. Next we bound the number of elements $i>i_0$ of $K'$. The product of the $\abs{F_i(X')}$ over $i\le i_0$ is at least $3^{-\Delta}2^\theta$, since each change divides a factor by at most $3$. The product over $K'$ without its last element is less than $2^\theta$. So the product over the $i>i_0$ in $K'$ other than the last one is less than $3^\Delta$, and there are at most $\Delta\log_23+1\le2\Delta+1$ such $i$. Finally, at most one index was added to each of the two sets. In total there are at most $\Delta+(2\Delta+1)+2$ exceptions.
\end{proof}

If $X$ is large, (b) gives $3^{\abs{\cK(X)}}\ge2^\theta$, so $\abs{\cK(X)}\ge\frac12\theta$.

\subsection{The links}
For a large $X$ let $d(X)$ be the first single index in $\cK(X)$, or the first element of $\cK(X)$ if no index is single at $X$. For $X\sim X'$ let $M(X,X')$ be the set of the indices $i\in\cK(X)\cap\cK(X')$ such that $U_i(X)=U_i(X')$, $i\ne d(X)$ if $X$ is large, and $i\ne d(X')$ if $X'$ is large. Let
\[
U(X,X')=\prod_{i\in M(X,X')}F_i(X),
\]
considered as a family of subsets of $R$, so that the other factors are $\emptyset$. Then $U(X,X')=U(X',X)\subseteq F_X\cap F_{X'}$. By Lemma~\ref{lem:trunc}(d), $F_X$ has at most $3\Delta+5$ factors which are not in $M(X,X')$, and each has size at most $3$; so
\begin{equation}\label{eq:links}
\abs{U(X,X')}\ge3^{-3\Delta-5}\max(\abs{F_X},\abs{F_{X'}}).
\end{equation}

Let $E_*$ be the set of the following edges of $\I(H)$ between elements of $\Gamma$: all vertical ones, and the horizontal ones between $X\cup Y$ and $X'\cup Y$, for $X\sim X'$ and $Y\in U(X,X')$. If $X$ is large, then
\begin{equation}\label{eq:private}
\text{a vertex }X\cup Y\text{ with }Y\cap C_{d(X)}\ne\emptyset\text{ is on no horizontal edge of }E_* .
\end{equation}

\section{Mixing after truncation}\label{sec:mixing}

\begin{proposition}\label{prop:gap}
Let $\gamma$ be as in Lemma~\ref{lem:mixing} below, and $B_1=B+4$. For $n$ large and every $f\colon\Gamma\to\R$ of mean $c$,
\[
\sum_{S\in\Gamma}(f(S)-c)^2\le n^{B_1}\sum_{SS'\in E_*}(f(S)-f(S'))^2 .
\]
\end{proposition}

By Lemma~\ref{lem:trunc}(b) the sizes of the blocks are $\nu(X)=2^{\min(w(X),\theta)}$ up to a bounded factor. We first consider these weights. For $\nu\colon\X\to(0,\infty)$ and $f\colon\X\to\R$ let
\[
\En_\nu(f)=\sum_{X\in\X}\sum_{v\in X}\nu(X)\bigl(f(X)-f(X\sm\{v\})\bigr)^2 .
\]
Hypothesis (b) of Theorem~\ref{thm:criterion} says that for every $f$ there is $c$ with $\sum_X(f(X)-c)^2\le n^B\En_1(f)$. The following lemma compares the removal of several vertices with single removals.

\begin{lemma}\label{lem:removal}
Suppose that $\nu(X)\le\nu(X')$ whenever $X'\subseteq X$. Let $T\subseteq A$ and $\varphi\colon\X\to[0,\infty)$. Then
\[
\sum_X\nu(X)\varphi(X\sm T)\le2^{\abs T}\sum_X\nu(X)\varphi(X),\qquad
\sum_X\nu(X)\bigl(f(X)-f(X\sm T)\bigr)^2\le4^{\abs T}\En_\nu(f).
\]
\end{lemma}

\begin{proof}
The map $X\mapsto X\sm T$ is at most $2^{\abs T}$-to-one, and $\nu(X)\le\nu(X\sm T)$. This gives the first inequality. For the second one remove the elements $v_1,\dots,v_t$ of $T$ one after the other, and let $\varphi_i(Z)=(f(Z)-f(Z\sm\{v_i\}))^2$. By the Cauchy--Schwarz inequality and the first part, the left side is at most $t\sum_{i=1}^t\sum_X\nu(X)\varphi_i(X\sm\{v_1,\dots,v_{i-1}\})\le t\sum_i2^{i-1}\sum_X\nu(X)\varphi_i(X)\le t2^{t-1}\En_\nu(f)$, and $t2^{t-1}\le4^t$.
\end{proof}

\begin{lemma}\label{lem:mixing}
There is $\gamma=\gamma(\Delta,\alpha)>0$ such that the following holds for $\nu(X)=2^{\min(w(X),\theta)}$ and $n$ large. For every $f\colon\X\to\R$ there is $c\in\R$ with $\sum_X\nu(X)(f(X)-c)^2\le n^{B+2}\En_\nu(f)$.
\end{lemma}

\begin{proof}
If $X'\subseteq X$ then $w(X)\le w(X')$, so Lemma~\ref{lem:removal} applies to $\nu$. For $t>0$ let $\Lambda_t(f)=\sum_{w(X)<t}\nu(X)f(X)^2$, and let $D=\Delta^2+1$.

\emph{Step 1: small blocks are left quickly.} We claim that, if $\gamma$ is small enough, there is a constant $C$ with
\begin{equation}\label{eq:level}
\Lambda_t(f)\le\tfrac14\Lambda_{t+D}(f)+C\,\En_\nu(f)\qquad\text{for all }f\text{ and all }t\le3\theta-D .
\end{equation}
For $r\in R$ and $X\in\X$ let $X_r=X\sm N(r)$. Then $r$ is available at $X_r$, and $w(X)\le w(X_r)\le w(X)+\Delta^2$ by \eqref{eq:wstep}. Let $q=q(r,X)=2^{\min(w(X_r),t+1)-\min(w(X),t+1)}$, so that $1\le q\le2^{\Delta^2}$. For real $a,b$ we have $(a-b)^2\ge(1-\frac1q)a^2-(q-1)b^2$, because $(a-qb)^2\ge0$. With $a=f(X)$ and $b=f(X_r)$ we obtain
\[
\sum_{r,X}\nu(X)\bigl(1-\tfrac1q\bigr)f(X)^2\le\sum_{r,X}\nu(X)(q-1)f(X_r)^2+\sum_{r,X}\nu(X)\bigl(f(X)-f(X_r)\bigr)^2 .
\]
The last sum is at most $4^\Delta\abs R\,\En_\nu(f)$, by Lemma~\ref{lem:removal} with $T=N(r)\cap A$. In the first sum on the right only the $X$ with $w(X)<t+1$ contribute, and then $w(X_r)<t+D$. By Lemma~\ref{lem:removal}, applied for each $r$ to the function $\varphi(Z)$ which is $f(Z)^2$ if $r$ is available at $Z$ and $w(Z)<t+D$, and $0$ otherwise, this sum is at most
\[
2^{\Delta^2+\Delta}\sum_{w(Z)<t+D}b(Z)\nu(Z)f(Z)^2\le2^{\Delta^2+\Delta}\cdot6\theta\,\Lambda_{t+D}(f),
\]
since $b(Z)\le2w(Z)\le6\theta$. On the left side consider the $X$ with $w(X)<t$ and the $r$ that are not available at $X$. There are at least $\abs R-6\theta\ge\frac12\abs R$ of them for each $X$, if $\gamma\le\alpha/12$, and $w(X_r)\ge w(X)+\log_2\frac32$, whence $q\ge\frac32$ and $1-\frac1q\ge\frac13$. So the left side is at least $\frac16\abs R\Lambda_t(f)$. As $\abs R\ge\alpha n$ and $\theta=\gamma n$, dividing by $\frac16\abs R$ gives \eqref{eq:level} if also $36\cdot2^{\Delta^2+\Delta}\gamma/\alpha\le\frac14$. We fix such a $\gamma$.

\emph{Step 2: iteration.} We apply \eqref{eq:level} repeatedly, starting from $t=\theta+\Delta$, about $(B+2)\log_2n$ times; for $n$ large the values of $t$ remain below $3\theta-D$. This gives
\begin{equation}\label{eq:low}
\Lambda_{\theta+\Delta}(f)\le n^{-2B-4}\sum_X\nu(X)f(X)^2+2C\,\En_\nu(f)\qquad\text{for all }f .
\end{equation}

\emph{Step 3: conclusion.} There are $X$ with $w(X)\ge\theta$, for instance $\emptyset$, because $w(\emptyset)\ge\frac12\abs R$. Subtracting a constant from $f$, we may assume that the sum of $f(X)$ over these $X$ is $0$. Let $g(X)=f(X)$ if $w(X)\ge\theta$ and $g(X)=0$ otherwise. As $g$ has sum $0$, hypothesis (b) gives $\sum_Xg(X)^2\le\sum_X(g(X)-c)^2\le n^B\En_1(g)$. We multiply this by $2^\theta$, which is the value of $\nu$ on $\{w\ge\theta\}$. Consider $X$ and $v\in X$, and recall that $w(X\sm\{v\})\ge w(X)$. If $w(X)\ge\theta$, then $g$ and $f$ agree at $X$ and at $X\sm\{v\}$. If $w(X)<\theta\le w(X\sm\{v\})$, then $g(X)=0$ and $w(X\sm\{v\})<\theta+\Delta$. Otherwise $g$ vanishes at both. A set is of the form $X\sm\{v\}$ for at most $n$ pairs $(X,v)$. So $2^\theta\En_1(g)\le\En_\nu(f)+n\Lambda_{\theta+\Delta}(f)$, and
\[
\sum_X\nu(X)f(X)^2\le\Lambda_{\theta+\Delta}(f)+2^\theta\sum_Xg(X)^2\le2n^{B+1}\Lambda_{\theta+\Delta}(f)+n^B\En_\nu(f).
\]
By \eqref{eq:low} the right side is at most $\frac12\sum_X\nu(X)f(X)^2+(4C+1)n^{B+1}\En_\nu(f)$ for $n\ge2$. The result follows for $n$ large.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:gap}]
Let $\bar f_X$ be the mean of $f(X\cup Y)$ over $Y\in F_X$, and let
\[
V_X=\sum(f(S)-f(S'))^2,\qquad E_{X,X'}=\sum_{Y\in U(X,X')}(f(X\cup Y)-f(X'\cup Y))^2,
\]
where the first sum is over the vertical edges $SS'$ of $F_X$. The Laplacians of an edge and of a path with three vertices have nonzero eigenvalues $2$ and $1,3$; so the least nonzero eigenvalue of the Laplacian of the product $F_X$ is at least $1$, and
\begin{equation}\label{eq:inner}
\sum_{Y\in F_X}(f(X\cup Y)-\bar f_X)^2\le V_X .
\end{equation}
By Lemma~\ref{lem:trunc}(b) and Lemma~\ref{lem:mixing} there is $c'$ with
\[
\sum_X\abs{F_X}(\bar f_X-c')^2\le9n^{B+2}\sum_X\sum_{v\in X}\abs{F_X}(\bar f_X-\bar f_{X\sm\{v\}})^2 .
\]
Let $X\sim X'$ and $U=U(X,X')$. For $Y\in U$ write $\bar f_X-\bar f_{X'}$ as the sum of $\bar f_X-f(X\cup Y)$, $f(X\cup Y)-f(X'\cup Y)$ and $f(X'\cup Y)-\bar f_{X'}$. Averaging over $U$ and using \eqref{eq:inner}, we get $(\bar f_X-\bar f_{X'})^2\le3\abs U^{-1}(V_X+E_{X,X'}+V_{X'})$. By \eqref{eq:links}, $\abs{F_X}/\abs U$ is bounded. A set $X$ has at most $n$ neighbours in $\X$. So
\[
\sum_{X\cup Y\in\Gamma}(f(X\cup Y)-c')^2\le\sum_XV_X+\sum_X\abs{F_X}(\bar f_X-c')^2\le C n^{B+3}\Bigl(\sum_XV_X+\sum_{X\sim X'}E_{X,X'}\Bigr).
\]
The left side is least for $c'=c$, and $Cn^{B+3}\le n^{B_1}$ for $n$ large.
\end{proof}

\section{Weights with vertex sums one}\label{sec:weights}

We construct weights on the edges of $\I(H)$ inside $\Gamma$ in two steps: approximate ones, as probabilities in a random matching, and then exact ones. A vertex $v$ of $H$ is \emph{mobile} at an independent set $S$ if $N(v)\cap S=\emptyset$; this means that $S\bigtriangleup\{v\}$ is independent. A vertex which is not mobile has a neighbour in $S$, and the elements of $S$ are mobile. So at least $n/(\Delta+1)$ vertices are mobile at $S$.

\subsection{A random matching}
Let $m=\lceil\sqrt n\,\rceil$, and let $v_0,\dots,v_m$ be independent uniform random vertices of $H$. Given these vertices and $S=X\cup Y\in\Gamma$, with $X\in\X$ and $Y\in F_X$, we choose a vertex $x$, or none, by the following rule. Let $P=\{v_0,\dots,v_m\}$.
\begin{itemize}
\item If $w(X\sm P)<\theta$, let $T=V(H)$.
\item If $w(X\sm P)\ge\theta$, there are two cases. If $v_0\in A$ and $N(v_0)\cap X=\emptyset$, let $X'=X\bigtriangleup\{v_0\}$. If moreover $Y\in U(X,X')$, we choose $x=v_0$; otherwise let $T$ be the union of the sets $U_i(X)$, $i\in M(X,X')$. In the remaining case let $T$ be the union of the sets $U_i(X)$, $i\in\cK(X)$.
\item Unless $x$ is already chosen, let $x$ be the first $v_i$ which is in $T$, is mobile at $S$, and is not adjacent to any of $v_0,\dots,v_{i-1}$. If there is none, no vertex is chosen.
\end{itemize}

\begin{lemma}\label{lem:matching}
If $x$ is chosen for $S\in\Gamma$, then $S\bigtriangleup\{x\}\in\Gamma$, and $x$ is chosen for $S\bigtriangleup\{x\}$.
\end{lemma}

\begin{proof}
Let $S'=S\bigtriangleup\{x\}$. As $x\in P$, the set $X\sm P$ is the same for $S$ and $S'$.

Suppose first that $w(X\sm P)<\theta$. If $S'\cap A=X'$, then $w(X)$ and $w(X')$ are at most $w(X\sm P)=w(X'\sm P)$. So $X$ and $X'$ are small, and their whole blocks are in $\Gamma$. Suppose now that $w(X\sm P)\ge\theta$. If $x=v_0$ with $Y\in U(X,X')$, then $S'=X'\cup Y\in\Gamma$, and the rule chooses $v_0$ for $S'$, because $U(X',X)=U(X,X')$. Otherwise $x$ is a vertex of a kept factor, and $S'=X\cup Y'$ with $Y'\in F_X$. In this case $T$ is the same for $S'$: it depends only on $X$ and $v_0$, and $Y'\in U(X,X')$ if and only if $Y\in U(X,X')$, since $Y$ and $Y'$ differ only in a component $C_i$ with $i\in M(X,X')$.

It remains to see that in the last step of the rule the first suitable term is the same for $S$ and $S'$. Let $x=v_i$. It is mobile at $S'$, and so it is suitable for $S'$. Let $j<i$. As $v_j$ is not adjacent to $v_i=x$, it is mobile at $S'$ if and only if it is mobile at $S$. So $v_j$ is not suitable for $S'$ either.
\end{proof}

Hence the sets $S$ for which a vertex is chosen are matched in pairs. For an edge $SS'$ of $\I(H)$ inside $\Gamma$ let $\omega_0(S,S')=\omega_0(S',S)$ be the probability that $S$ is matched with $S'$.

\begin{lemma}\label{lem:omega}
For $n$ large the following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The sum of $\omega_0$ at every $S\in\Gamma$ is at least $1-n^{-k-1}$ and at most $1$.
\item $\omega_0\le2n^{-1/2}$, and $\omega_0\ge1/n$ on $E_*$.
\item If $X$ is large, the horizontal edges at the vertices $X\cup Y$ on which $\omega_0>0$ are in $E_*$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The sum at $S$ is the probability that a vertex is chosen for $S$. Suppose that none is. Then no $v_i$ with $1\le i\le m$ is in $T$, mobile at $S$ and not adjacent to the previous terms. If $T\ne V(H)$, then $w(X\sm P)\ge\theta$. By \eqref{eq:wstep}, $w(X)\ge\theta-\Delta(m+1)\ge\frac12\theta$, so $\cK(X)$ has at least $\frac14\theta$ elements, by \eqref{eq:wb} if $X$ is small, and $T$ is a union of sets $U_i(X)$ for at least $\frac14\theta-3\Delta-5\ge\frac15\theta$ indices $i$, by Lemma~\ref{lem:trunc}(d). Each of these sets contains a vertex which is mobile at $S$: an element of $Y$, or any element if $Y\cap C_i=\emptyset$. So in all cases at least $2cn$ elements of $T$ are mobile at $S$, for a constant $c>0$. Now $V(H)$ and the possible sets $T\ne V(H)$ are determined by $X$ and $v_0$. The second one only matters if $w(X)\ge\frac12\theta$, as we have just seen. For each of these two candidates, given $v_0,\dots,v_{i-1}$, the probability that $v_i$ is a mobile element of it and not adjacent to the previous terms is at least $2c-\Delta(m+1)/n\ge c$. So the probability that no vertex is chosen is at most $2(1-c)^m\le n^{-k-1}$.

(b) If $S$ is matched with $S\bigtriangleup\{x\}$ then $x\in P$, which has probability at most $(m+1)/n\le2n^{-1/2}$. Let now $S$ and $S\bigtriangleup\{x\}$ be joined by an edge of $E_*$. We claim that $x$ is chosen whenever $v_0=x$. It is mobile at $S$, so this is clear if $T=V(H)$. Let $w(X\sm P)\ge\theta$. If $x\in R$, then $x$ belongs to a kept factor, and $T$ is the union of the $U_i(X)$, $i\in\cK(X)$; so $x\in T$. If $x\in A$, then $Y\in U(X,X')$ by the definition of $E_*$, and $x=v_0$ is chosen.

(c) If $w(X)\ge\theta$, then $w(X\sm P)\ge\theta$, and an element of $A$ is chosen only if $Y\in U(X,X')$.
\end{proof}

\subsection{Exact weights}
Let $\zeta\colon\Gamma\to[0,n^{-k}]$ be such that
\begin{equation}\label{eq:b}
\sum_{S\in\Gamma}\chi(S)(1-\zeta(S))=0 .
\end{equation}

\begin{proposition}\label{prop:exact}
For $n$ large there are symmetric weights $W(S,S')\ge0$ on the edges of $\I(H)$ inside $\Gamma$, with sum $1-\zeta(S)$ at each $S\in\Gamma$, such that $W\ge\frac1{2n}$ on $E_*$, all nonzero values are at least $n^{-k-2}$ and at most $3n^{-1/2}$, and $W=0$ on the horizontal edges at large $X$ which are not in $E_*$.
\end{proposition}

\begin{proof}
Let $\omega=\omega_0$, except that $\omega=0$ on the edges where $\omega_0<n^{-k-2}$. The sum of $\omega$ at $S$ is $1-\phi(S)$ with $0\le\phi\le n^{-k-1}+n\cdot n^{-k-2}\le n^{-k}$. Since $\omega$ is symmetric and $\chi$ changes sign along each edge, $\sum\chi(1-\phi)=0$. With \eqref{eq:b}, the function $h=\chi(\phi-\zeta)$ has sum $0$, and $\abs h\le n^{-k}$. Let $\mathcal Lf(S)=\sum(f(S)-f(S'))$, the sum being over the $S'$ with $SS'\in E_*$. We look for $g$ with $\mathcal Lg=h$. The operator $Q=I-\mathcal L/(2n)$ is a symmetric stochastic matrix with diagonal entries at least $\frac12$, since the degrees in $E_*$ are at most $n$. By Proposition~\ref{prop:gap}, its eigenvalues on functions of sum $0$ are between $0$ and $1-\eps$, with $\eps=\frac12n^{-B_1-1}$. So $g=\frac1{2n}\sum_{t\ge0}Q^th$ converges and satisfies $\mathcal Lg=h$. The terms are bounded by $\norm h_\infty$, and also by $\norm{Q^th}_2\le(1-\eps)^t2^{n/2}\norm h_\infty$, since $\abs\Gamma\le2^n$. We use the second bound for $t\ge n^{B_1+3}$; the sum of these terms is at most $\eps^{-1}\e^{-n^2/2}2^{n/2}\norm h_\infty$. Hence $\norm g_\infty\le n^{B_1+3}\norm h_\infty\le n^{-2}$ for $n$ large, because $k=B_1+5$.

On the edges $SS'\in E_*$ let $W(S,S')=\omega(S,S')+\chi(S)(g(S)-g(S'))$, and $W=\omega$ on the other edges. This is symmetric because $\chi(S')=-\chi(S)$. The sum at $S$ is $1-\phi(S)+\chi(S)\mathcal Lg(S)=1-\zeta(S)$. On $E_*$ the change is at most $2n^{-2}\le\frac1{2n}$, whereas $\omega\ge\frac1n$. The other assertions follow from Lemma~\ref{lem:omega}.
\end{proof}

\section{Proof of Theorem~\ref{thm:criterion}}\label{sec:proof}

The necessity is~\eqref{eq:necessary}. Let $n$ be large. We have to find a Hamilton cycle if $s(H)=0$ and a Hamilton path if $s(H)=\pm1$.

\subsection{A cycle or a path in the truncated family}

\begin{proposition}\label{prop:central}
For $n$ large there is a Hamilton cycle, if $s(H)=0$, or a Hamilton path, if $s(H)=\pm1$, in the graph of the edges of $\I(H)$ inside $\Gamma$, with the following property. If $X$ is large, all edges of this cycle or path at the vertices $X\cup Y$ with $Y\cap C_{d(X)}\ne\emptyset$ are vertical, and there are two of them at each such vertex.
\end{proposition}

\begin{proof}
\emph{Balanced case.} Let $s(H)=0$. By Lemma~\ref{lem:trunc}(a) we can take $\zeta=0$ in \eqref{eq:b}. Let $W$ be the symmetric matrix on $V=\Gamma$ given by Proposition~\ref{prop:exact}. We check that it is admissible at scale $n$ for the parameters $a=\frac15$, $B'=B_1+2$, $D=k+3$ and a function $\nloc$ which depends only on $\Delta,B,\alpha$. The row sums are $1$, the diagonal is $0$ and $\abs\Gamma\le2^n$: this is \ref{H1}. The classes are $\{\chi=1\}$ and $\{\chi=-1\}$, and \ref{H2} holds with $r=2$ by Lemma~\ref{lem:two}. By Proposition~\ref{prop:gap}, for every $f$ of mean $c$,
\[
\frac12\sum_{S,S'}W(S,S')(f(S)-f(S'))^2\ge\frac1{2n}\sum_{SS'\in E_*}(f(S)-f(S'))^2\ge\frac12n^{-B_1-1}\sum_S(f(S)-c)^2,
\]
and Lemma~\ref{lem:two} gives \ref{H3}. Condition \ref{H4} is in Proposition~\ref{prop:exact}. The graph $\I(H)$ is a subgraph of the hypercube of dimension $n$ and the entries are at most $3n^{-1/2}$. So, for $\abs S,\abs T\le n^K$, Lemma~\ref{lem:norm} gives $\norm{W_{S,T}}\le4\sqrt{3n^{-1/2}\log_2(2n^K)}$, which is at most $n^{-1/5}$ for $n$ larger than some $\nloc(K)$. This is \ref{H5}. By Theorem~\ref{thm:real} there is a Hamilton cycle on which $W>0$. By Proposition~\ref{prop:exact}, its horizontal edges at large $X$ are in $E_*$, and the last assertion follows from \eqref{eq:private}.

\emph{Gap one.} Let $s(H)=\pm1$, and let $\chi'=s(H)\chi$, so that $\sum_\Gamma\chi'=1$. The set $\emptyset\in\X$ is large, because $w(\emptyset)\ge\frac12b(\emptyset)=\frac12\abs R\ge\frac12\alpha n>\theta$. Consider the vertices $Y\in F_\emptyset$ of its block with $Y\cap C_{d(\emptyset)}=\emptyset$. They form a product of $\abs{\cK(\emptyset)}-1\ge\theta/2-1$ factors, with signed sum $0$ or $\pm1$. So at least $\frac12(2^{\theta/2-1}-1)\ge n^k$ of them satisfy $\chi'=1$. Let $\ZZ_0$ be a set of $n^k$ of these ($n$ and $k$ are integers), and let $\zeta=n^{-k}\1_{\ZZ_0}$. Then $\sum_\Gamma\chi'(1-\zeta)=1-1=0$, which is \eqref{eq:b}. Let $W$ be given by Proposition~\ref{prop:exact}. Add a new element $*$ to $\Gamma$, and put $W(S,*)=W(*,S)=\zeta(S)$ and $W(*,*)=0$. All row sums are now $1$.

We check admissibility on $V=\Gamma\cup\{*\}$, for the same parameters. If $*$ is put in the class $\{\chi'=-1\}$, then $W$ vanishes inside the two classes, and Lemma~\ref{lem:two} gives \ref{H2}. For \ref{H3} let $f\colon V\to\R$, let $c$ be its mean over $\Gamma$, $\Sigma_1=\sum_\Gamma(f(S)-c)^2$, $\Sigma_2=\frac12\sum_{S,S'\in\Gamma}W(S,S')(f(S)-f(S'))^2$ and $\Sigma_3=\sum_S\zeta(S)(f(*)-f(S))^2$. As above, $\Sigma_1\le2n^{B_1+1}\Sigma_2$. Since $\zeta$ has sum $1$ and values at most $1$, we have $(f(*)-c)^2\le2\Sigma_3+2\sum_S\zeta(S)(f(S)-c)^2\le2\Sigma_3+2\Sigma_1$. So $\Sigma_1+(f(*)-c)^2\le3\Sigma_1+2\Sigma_3\le n^{B_1+2}(\Sigma_2+\Sigma_3)$, which is \eqref{eq:poincare}. The conditions \ref{H1} and \ref{H4} are clear, as $\zeta$ has the values $0$ and $n^{-k}$. For \ref{H5}, the row and the column of $*$ have norm $\norm\zeta_2=n^{-k/2}$, which is negligible in the estimate above. By Theorem~\ref{thm:real} there is a Hamilton cycle on $V$ on which $W>0$. We remove $*$, whose neighbours are in $\ZZ_0$, and get a Hamilton path of $\Gamma$. Its ends are in $\ZZ_0$, so they are not vertices $X\cup Y$ with $X$ large and $Y\cap C_{d(X)}\ne\emptyset$, and the last assertion follows as before.
\end{proof}

\subsection{Paths in products}
Let $F_1,\dots,F_h$ be paths with at least two vertices, for instance the active $F_i(X)$. We say that an edge of $F_1\sq\dots\sq F_h$ has direction $i$ if it changes the $i$-th component.

\begin{lemma}\label{lem:snake}
Let $\Pi=F_1\sq\dots\sq F_h$, and let $K_2$ have vertices $0,1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $i$, the graph $\Pi$ has a Hamilton path which contains all edges of direction $i$.
\item For every edge $e$ of $\Pi$ and $\epsilon\in\{0,1\}$ there is a Hamilton cycle of $K_2\sq \Pi$ which contains $\{\epsilon\}\times e$, and $\abs \Pi-1$ edges in each of the two copies $\{0\}\times \Pi$ and $\{1\}\times \Pi$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By induction on $h$, the product of the $F_{i'}$ with $i'\ne i$ has a Hamilton path $z_1,\dots,z_N$ (a single vertex if $h=1$). Run through $F_i\times\{z_1\}$, then through $F_i\times\{z_2\}$ in the opposite direction, and so on. (b) If $e$ has direction $i$, let $y_1,\dots,y_M$ be a path as in (a). It contains $e$, and the cycle $(0,y_1),\dots,(0,y_M),(1,y_M),\dots,(1,y_1)$ has the required properties.
\end{proof}

\subsection{Reinsertion}
Let $\mathcal H$ be the cycle or path of Proposition~\ref{prop:central}. Let $X$ be large, with a nonempty set $O$ of omitted active indices, and $D_X=\prod_{i\in O}F_i(X)$. The block of $X$ is $F_X\sq D_X$, and $\mathcal H$ covers the copy $F_X\times\{\emptyset\}$. We attach the other copies $F_X\times\{Z\}$, $Z\in D_X\sm\{\emptyset\}$. This only changes vertical edges of the block, so we can treat the sets $X$ one after the other. The basic operation is the following. Let $\mathcal H_1$ be a cycle or a path, and $\mathcal H_2$ a cycle disjoint from it. Suppose that $\mathcal H_1$ contains an edge $yy'$ of the copy of index $Z_0$, that $\mathcal H_2$ contains the corresponding edge of the copy of index $Z$, and that $Z_0$ and $Z$ are adjacent in $D_X$. Remove the two edges and add the two edges between the copies which join their corresponding ends; these are edges of $\I(H)$, because $Z_0$ and $Z$ differ by one vertex. The result is a cycle, or a path with the same ends as $\mathcal H_1$, on the union of the two vertex sets.

\emph{Usable edges.} If $d=d(X)$ is single at $X$, we call \emph{usable} the edges of $F_X$ which do not have direction $d$; otherwise all edges of $F_X$ are usable. We claim that $\mathcal H$ contains at least $\abs{F_X}/4$ usable edges of the copy $\emptyset$. By Proposition~\ref{prop:central}, each vertex with $Y\cap C_d\ne\emptyset$ is on two vertical edges of $\mathcal H$. If $d$ is single, there are $\frac12\abs{F_X}$ such vertices, and at least one of the two edges is usable. If $d$ is double, there are $\frac23\abs{F_X}$ such vertices, and both edges are usable. As an edge is counted at most twice, the claim follows. For $n$ large, $\abs{F_X}/4\ge2^\theta/4\ge2n$.

\emph{Units.} We partition $D_X\sm\{\emptyset\}$ into units, which are attached one at a time.
Case 1: some index is single at $X$. Then $d$ is single, and $F_X=K_2\sq \Pi$, where $K_2=F_d(X)$ and $\Pi$ is the product of the other kept factors. A unit is a single element $Z$. By Lemma~\ref{lem:snake}(b), every usable edge of the copy $Z$ is on a Hamilton cycle of this copy which has $2(\abs \Pi-1)=\abs{F_X}-2$ usable edges.

Case 2: no index is single at $X$. By Lemma~\ref{lem:trunc}(c), $\abs O=2q$ is even and not $0$, and $D_X$ is a product of $2q$ paths with three vertices, with centres $\emptyset$. Then $D_X\sm\{\emptyset\}$ has a perfect matching: group the elements of $O$ in $q$ pairs; the product of two paths with three vertices is a $3\times3$ grid, which without its centre is a cycle with eight vertices, and we fix a perfect matching of it; for $Z\ne\emptyset$ take the first pair on which $Z$ is not $\emptyset$, and change $Z$ on this pair according to this matching. A unit is a pair $\{Z,Z'\}$ of the resulting matching. Its two copies form a graph $K_2\sq F_X$, and by Lemma~\ref{lem:snake}(b) every edge of one of the two copies is on a Hamilton cycle of this graph which has $\abs{F_X}-1$ edges in each copy.

\emph{Conclusion.} The graph $D_X$ is connected. So, as long as some unit is missing, one of them has an element $Z$ adjacent in $D_X$ to an index $Z_0$ that is already covered. We choose a usable edge of the current cycle or path in the copy $Z_0$, and a Hamilton cycle of the unit as above which contains the corresponding edge of the copy $Z$, and apply the basic operation. There is always such an edge: a copy $Z_0$ is used in this way at most once for each neighbour of $Z_0$ in $D_X$, that is, at most $n$ times; each use removes one edge from it; and after its own attachment it had at least $\min(2n,\abs{F_X}-3)>n$ usable edges. At the end we have a Hamilton cycle or path of $\I(H)$.\qed

\section{Applications}\label{sec:applications}

\subsection{Canonical paths}\label{sec:canonical}
The method is that of Jerrum and Sinclair~\cite{JS}. The graphs $H[I\bigtriangleup F]$ below consist of paths and cycles, and have pathwidth at most $2$; so the lemma is, up to the constants, a case of a theorem of Dyer, Greenhill and M\"uller~\cite[Theorem~1 and its proof]{DGM}. Here we order the elements of $I\bigtriangleup F$ by a greedy rule.

\begin{lemma}\label{lem:canonical}
Let $H$ be a graph with $n$ vertices and maximum degree at most $\Delta$, let $A\subseteq V(H)$, and let $\X$ be the set of the independent sets of $H$ contained in $A$. Suppose that for all $I,F\in\X$ the graph $H[I\bigtriangleup F]$ has maximum degree at most $2$. Then for every $f\colon\X\to\R$ of mean $c$,
\[
\sum_{X\in\X}(f(X)-c)^2\le2n(n+1)^5(4^\Delta n+1)\,\En_1(f).
\]
In particular \eqref{eq:hypothesis} holds with $B=8$ if $n$ is large in terms of $\Delta$.
\end{lemma}

\begin{proof}
\emph{The order.} Let $D\subseteq A$ be such that $H[D]$ has maximum degree at most $2$. We can enumerate $D$ as $y_1,\dots,y_d$ such that for each $j$ at most two elements of $D\sm\{y_1,\dots,y_j\}$ have a neighbour in $\{y_1,\dots,y_j\}$. We call these elements waiting, and choose $y_{j+1}$ among them if there are any. Then $y_{j+1}$ has a neighbour among the previous elements, so it has at most one neighbour among the later ones: one waiting element disappears and at most one is added. If there is no waiting element, we choose any element for $y_{j+1}$, and at most two are added. We fix such an enumeration for each $D$, which depends on $D$ only, and let $S_j(D)=\{y_1,\dots,y_j\}$ for $j\le d$ and $S_j(D)=D$ for $j>d$.

\emph{The paths.} Let $I,F\in\X$ and $D=I\bigtriangleup F$. For $0\le j\le n$ and $S=S_j(D)$ let
\[
P_j(I,F)=\{x\in I\sm S:x\text{ has a neighbour in }F\cap S\},\qquad Z_j(I,F)=(F\cap S)\cup\bigl((I\sm S)\sm P_j(I,F)\bigr).
\]
Then $Z_j=Z_j(I,F)\in\X$, $Z_0=I$ and $Z_n=F$. The elements of $P_j(I,F)$ are not in $F$, so they are waiting elements of $D$, and $\abs{P_j(I,F)}\le2$. Let $j<d$ and $y=y_{j+1}$. If $y\in I\sm F$, then $Z_{j+1}=Z_j\sm\{y\}$. If $y\in F\sm I$, then $Z_{j+1}\sm\{y\}=Z_j\sm N(y)$. For $M\in\X$ let
\[
G(M)=\sum_{y\in A}\bigl(f(M)-f(M\sm N(y))\bigr)^2+\sum_{y\in A}\bigl(f(M)-f(M\sm\{y\})\bigr)^2 .
\]
In both cases $(f(Z_j)-f(Z_{j+1}))^2\le2G(Z_j)+2G(Z_{j+1})$. By Lemma~\ref{lem:removal} with $\nu=1$, $\sum_MG(M)\le(4^\Delta n+1)\En_1(f)$. By the Cauchy--Schwarz inequality,
\begin{equation}\label{eq:paths}
\sum_{I,F}(f(I)-f(F))^2\le n\sum_{j<n}\sum_{I,F}\bigl(f(Z_j)-f(Z_{j+1})\bigr)^2\le4n\sum_{j=0}^n\sum_{I,F}G(Z_j(I,F)).
\end{equation}

\emph{The encoding.} We claim that for given $j$ and $M\in\X$ there are at most $\abs\X(n+1)^4$ pairs $(I,F)$ with $Z_j(I,F)=M$. It suffices to show that $(I,F)$ is determined by $M$, by $Z_j(F,I)\in\X$ and by the sets $P_j(I,F)$, $P_j(F,I)$, which have at most two elements each. Let $S=S_j(D)$; it is the same for $(I,F)$ and $(F,I)$. We know the sets
\[
M\cup P_j(I,F)=(F\cap S)\cup(I\sm S),\qquad Z_j(F,I)\cup P_j(F,I)=(I\cap S)\cup(F\sm S).
\]
Their symmetric difference is $I\bigtriangleup F=D$. So we know $D$, hence $S$, hence the parts of $I$ and of $F$ inside and outside $S$. This proves the claim.

\emph{Conclusion.} The left side of \eqref{eq:paths} is $2\abs\X\sum_X(f(X)-c)^2$, and the right side is at most $4n(n+1)\abs\X(n+1)^4(4^\Delta n+1)\En_1(f)$.
\end{proof}

\subsection{Maximum degree at most 5}\label{sec:five}
Hypothesis (b) of Theorem~\ref{thm:criterion} also holds if $H[A]$ has maximum degree at most $5$. We first recall some terms. The \emph{Glauber dynamics} with \emph{fugacity} $\lambda>0$ is the Markov chain on the independent sets of $H[A]$ that chooses a vertex $v\in A$ uniformly and replaces the current set $X$ by $X\cup\{v\}$ with probability $\lambda/(1+\lambda)$ and by $X\sm\{v\}$ otherwise, always by the latter if $X\cup\{v\}$ is not independent. For $\lambda=1$ its stationary distribution is uniform, and its \emph{gap} is the largest $\kappa$ such that \eqref{eq:hypothesis} holds for all $f$ with $1/(2\abs A\kappa)$ in place of $n^B$.

That the gap is polynomial here is not new. Anari, Liu and Oveis Gharan~\cite{ALO} introduced spectral independence, and deduced that the Glauber dynamics for independent sets of fugacity $\lambda$ mixes in polynomial time for all $\lambda$ below the critical value $\lambda_c(\Delta)=(\Delta-1)^{\Delta-1}/(\Delta-2)^\Delta$; here $\lambda=1<\lambda_c(5)=\frac{256}{243}$. Chen, Liu and Vigoda~\cite{CLV} obtained the optimal mixing time $O(n\log n)$. We only need a polynomial loss, with any exponent, and give a short self-contained proof. It follows the method of~\cite{ALO} and of~\cite{CLVa}, where the total influence \emph{of} a vertex is bounded by a contraction argument with the potential function of Li, Lu and Yin~\cite{LLY}; in our case this potential amounts to the weight $\sqrt p$ below. We remove vertices one at a time instead of using a tree of self-avoiding walks, and replace the simplicial complexes of~\cite{ALO} by an induction on the number of vertices.

The plan is as follows. To know whether a vertex $u$ is in the random independent set changes the probabilities of the other vertices by a bounded total amount (Lemma~\ref{lem:influence}). Therefore the parts of the variance of a function that are explained by the single vertices add up to at most a constant $L$ times the variance (Lemma~\ref{lem:spectral}). So, on average over $v$, fixing the state of one vertex $v$ of a set of $k+1$ vertices loses at most a factor $1/(1-\frac L{k+1})$, and the product of these factors is polynomial (Proposition~\ref{prop:five}).

Let $A\subseteq V(H)$. For $S\subseteq A$ let $\X(S)$ be the set of the independent sets of $H$ contained in $S$, and let $p_S(v)$ be the probability that a uniformly random $X\in\X(S)$ contains $v$; so $p_S(v)=0$ if $v\notin S$. For $u\in S$ let $S-u=S\sm\{u\}$ and $S_u=S\sm(\{u\}\cup N(u))$. The elements of $\X(S)$ which do not contain $u$ form $\X(S-u)$, and the others are the sets $Y\cup\{u\}$ with $Y\in\X(S_u)$. Hence
\begin{equation}\label{eq:pu}
p_S(u)=\frac{\abs{\X(S_u)}}{\abs{\X(S_u)}+\abs{\X(S-u)}}\in(0,\tfrac12].
\end{equation}
The \emph{influence} of $u$ on $v$ is $\delta_S(u,v)=\PP(v\in X\mid u\in X)-\PP(v\in X\mid u\notin X)$. It is $1$ if $v=u$, and $p_{S_u}(v)-p_{S-u}(v)$ otherwise. Let $\Lambda_S(u)=\sum_{v\in A}\abs{\delta_S(u,v)}$. Since $p_S(v)-p_{S-u}(v)=p_S(u)\bigl(\PP(v\in X\mid u\in X)-p_{S-u}(v)\bigr)$,
\begin{equation}\label{eq:remove}
p_{S-u}(v)-p_S(v)=-p_S(u)\,\delta_S(u,v)\qquad(u\in S,\ v\in A).
\end{equation}

\begin{lemma}\label{lem:influence}
If $H[A]$ has maximum degree at most $5$, then $\Lambda_S(r)\le1000$ for all $S\subseteq A$ and $r\in S$.
\end{lemma}

\begin{proof}
\emph{Recursion.} Let $u_1,\dots,u_d$ be the neighbours of $r$ in $S$, let $T_i=S\sm\{r,u_1,\dots,u_{i-1}\}$ and $p_i=p_{T_i}(u_i)$. Then $T_1=S-r$, $T_i-u_i=T_{i+1}$ and $T_{d+1}=S_r$. Adding the equalities \eqref{eq:remove} for $(T_i,u_i)$ we get $\delta_S(r,v)=-\sum_ip_i\,\delta_{T_i}(u_i,v)$ for $v\ne r$, and therefore
\begin{equation}\label{eq:recursion}
\Lambda_S(r)\le1+\sum_{i=1}^dp_i\,\Lambda_{T_i}(u_i).
\end{equation}
Moreover $\abs{\X(T_{i+1})}=(1-p_i)\abs{\X(T_i)}$. So $\abs{\X(S_r)}=\Pi\abs{\X(S-r)}$ with $\Pi=\prod_i(1-p_i)$, and $p_S(r)=\Pi/(1+\Pi)$ by \eqref{eq:pu}. As $r\notin T_i$, the vertex $u_i$ has at most $4$ neighbours in $T_i$.

\emph{Contraction.} We claim that, if $d\le4$,
\begin{equation}\label{eq:contraction}
p_S(r)\Bigl(\sum_i\sqrt{p_i}\Bigr)^2\le\tfrac{97}{100}.
\end{equation}
Let $y=1-\frac14\sum_ip_i\in[0,1]$. By the inequality between the arithmetic and geometric means, applied to the $1-p_i$ and $4-d$ numbers equal to $1$, we have $\Pi\le y^4$, and $(\sum_i\sqrt{p_i})^2\le4\sum_ip_i=16(1-y)$ by the Cauchy--Schwarz inequality. So the left side of \eqref{eq:contraction} is at most $16(1-y)y^4/(1+y^4)$. This is at most $\frac{97}{100}$ if $y^4(15.03-16y)\le0.97$. For $y\ge0$ the maximum of $y^4(15.03-16y)$ is attained at $y=15.03/20$, and it is $15.03^5/800\,000<0.96$. This is the only place where the bound $5$ on the degree is essential: with five neighbours $u_i$ instead of four, the same estimate would give a constant larger than $1$.

\emph{Conclusion.} We show by induction on $\abs S$ that $\Lambda_S(r)\sqrt{p_S(r)}\le200$ if $r$ has at most $4$ neighbours in $S$. By the induction hypothesis $p_i\Lambda_{T_i}(u_i)\le200\sqrt{p_i}$. So \eqref{eq:recursion} and \eqref{eq:contraction} give $\Lambda_S(r)\sqrt{p_S(r)}\le1+200\sqrt{0.97}<1+200\cdot0.985<200$. If $r$ has $5$ neighbours in $S$, we apply this to the $(T_i,u_i)$ in \eqref{eq:recursion}. As $\sqrt{p_i}\le\sqrt{1/2}<0.71$, we get $\Lambda_S(r)\le1+5\cdot200\cdot0.71<1000$. If $r$ has at most $4$, the same estimate holds.
\end{proof}

The next lemma is the variational form of spectral independence. We write $\E$ for the mean over $\X(S)$.

\begin{lemma}\label{lem:spectral}
Let $S\subseteq A$ and suppose that $\Lambda_S(u)\le L$ for all $u\in S$. If $h\colon\X(S)\to\R$ has mean $0$, then
\[
\sum_{v\in S}\frac{\E[h\1_{v\in X}]^2}{p_S(v)(1-p_S(v))}\le L\,\E[h^2].
\]
\end{lemma}

\begin{proof}
Let $w_v=p_S(v)(1-p_S(v))$, $c_v=\E[h\1_{v\in X}]$, $a_v=c_v/w_v$, and let $Q=\sum_vc_v^2/w_v$ be the left side. Let $C_{uv}$ be the covariance of $\1_{u\in X}$ and $\1_{v\in X}$. Then $C_{uv}=C_{vu}=w_u\delta_S(u,v)$. Let $g=\sum_va_v(\1_{v\in X}-p_S(v))$. We have $\E[hg]=\sum_va_vc_v=Q$ and
\[
\E[g^2]=\sum_{u,v}a_ua_vC_{uv}\le\sum_{u,v}\tfrac12(a_u^2+a_v^2)\abs{C_{uv}}=\sum_ua_u^2\sum_v\abs{C_{uv}}\le\sum_ua_u^2w_uL=LQ .
\]
By the Cauchy--Schwarz inequality $Q^2\le\E[h^2]\,LQ$.
\end{proof}

\begin{proposition}\label{prop:five}
Let $L\ge1$ be an integer such that $\Lambda_S(u)\le L$ for all $S\subseteq A$ and $u\in S$. Then for all $S\subseteq A$ and all $f\colon\X(S)\to\R$ of mean $c$,
\begin{equation}\label{eq:induction}
\sum_{X\in\X(S)}(f(X)-c)^2\le L2^L\binom{\max(\abs S,L)}L\,\sum_{X\in\X(S)}\sum_{u\in X}\bigl(f(X)-f(X\sm\{u\})\bigr)^2 .
\end{equation}
In particular, if $H[A]$ has maximum degree at most $5$, then \eqref{eq:hypothesis} holds with $B=1001$ for $n$ large.
\end{proposition}

\begin{proof}
Let $\En(f)$ be the double sum on the right. If $\abs S\le L$, we remove the elements of $X\in\X(S)$ one by one; by the Cauchy--Schwarz inequality $(f(X)-f(\emptyset))^2\le L\,\En(f)$. There are at most $2^L$ sets $X$, and the left side of \eqref{eq:induction} increases if we replace $c$ by $f(\emptyset)$.

Let now $\abs S=k+1$ with $k\ge L$, and suppose that \eqref{eq:induction} holds for all smaller sets. Let $K=L2^L\binom kL$, $h=f-c$ and $V=\sum_Xh(X)^2$. Fix $v\in S$, and divide $\X(S)$ into the sets which do not contain $v$ and those which do. These two parts correspond to $\X(S-v)$ and $\X(S_v)$, to which \eqref{eq:induction} applies with the constant $K$. The sum $V$ is the sum of the two sums of squared deviations from the means of the two parts, and of a term due to the two means, which are $-D/b$ and $D/a$, where $a$ and $b$ are the numbers of $X\in\X(S)$ with $v\in X$ and $v\notin X$, and $D=\sum_{X\ni v}h(X)$. With $N=a+b=\abs{\X(S)}$ this term is
\[
\frac{D^2}a+\frac{D^2}b=\frac{ND^2}{ab}=N\,\frac{\E[h\1_{v\in X}]^2}{p_S(v)(1-p_S(v))} .
\]
So
\[
V\le K\sum_{X\in\X(S)}\ \sum_{u\in X,\,u\ne v}\bigl(f(X)-f(X\sm\{u\})\bigr)^2+N\,\frac{\E[h\1_{v\in X}]^2}{p_S(v)(1-p_S(v))} .
\]
We sum over the $k+1$ elements $v$ of $S$. In the double sums each term $(X,u)$ occurs for the $k$ elements $v\ne u$, so they add up to $k\,\En(f)\le(k+1)\En(f)$. By Lemma~\ref{lem:spectral} the last terms give at most $N L\,\E[h^2]=LV$. Hence $(k+1)V\le K(k+1)\En(f)+LV$, that is,
\[
V\le\frac{k+1}{k+1-L}\,K\,\En(f)=L2^L\binom{k+1}L\,\En(f).
\]
This proves \eqref{eq:induction}. For the last assertion, Lemma~\ref{lem:influence} allows $L=1000$. For $S=A$ and $n\ge L2^L$ the constant is at most $n\cdot n^{L}$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:positive}}
\emph{(i) Maximum degree at most $7$.} By a theorem of Lov\'asz~\cite{Lov}, a graph of maximum degree at most $s+t+1$ can be divided into two parts that induce graphs of maximum degree at most $s$ and at most $t$. We include the proof for $s=5$, $t=1$, since we also need a bound on $\abs R$.

\begin{lemma}\label{lem:partition}
The vertex set of a graph $H$ with $n$ vertices and maximum degree at most $7$ has a partition $A\sqcup R$ such that $H[A]$ has maximum degree at most $5$, $H[R]$ has maximum degree at most $1$, and $\abs R\ge n/8$.
\end{lemma}

\begin{proof}
Choose a partition for which $e(A)+e(R)+4\abs R$ is minimal, where $e$ is the number of edges inside a part. If a vertex of $A$ had at least $6$ neighbours in $A$, it would have at most one in $R$, and moving it to $R$ would change this quantity by at most $-6+1+4<0$. If a vertex of $R$ had $j\ge2$ neighbours in $R$, it would have at most $7-j$ in $A$, and moving it to $A$ would change it by at most $-j+(7-j)-4=3-2j<0$. So the degrees are as required. As long as there is a vertex of $A$ without neighbour in $R$, move it to $R$; this preserves both bounds. At the end every vertex of $A$ has a neighbour in $R$, so $\abs A\le7\abs R$.
\end{proof}

By Proposition~\ref{prop:five}, Theorem~\ref{thm:criterion} applies with $\Delta=7$, $\alpha=\frac18$ and $B=1001$.

\emph{(ii) Bipartite graphs.} Let $R$ be the larger side and $A$ the other one. Then $\abs R\ge n/2$, and $H[R]$ has no edge. All subsets of $A$ are independent, so $\I(H[A])$ is a hypercube. The least nonzero eigenvalue of its Laplacian is $2$, and \eqref{eq:hypothesis} holds with $B=1$. So Theorem~\ref{thm:criterion} applies with $\alpha=\frac12$.

\emph{(iii) Matchings.} Let $H$ be the line graph of $G$, and $n$ the number of its vertices, that is, of edges of $G$. The independent sets of $H$ are the matchings of $G$, and the maximum degree of $H$ is at most $2\Delta$. Let $R$ be a maximal matching of $G$, and $A$ the set of the other edges. Then $R$ is a maximal independent set of $H$, so $\abs R\ge n/(2\Delta+1)$. Let $I$ and $F$ be matchings. An edge of $I$ has two ends, so it meets at most two edges of $F$, and no other edge of $I$; the same holds with $I$ and $F$ exchanged. So Lemma~\ref{lem:canonical} gives \eqref{eq:hypothesis}, and Theorem~\ref{thm:criterion} applies.\qed

\begin{remark}\label{rem:claw}
In a claw-free graph $H$ a vertex of an independent set $I$ has at most two neighbours in an independent set $F$. So we can apply Lemma~\ref{lem:canonical} and Theorem~\ref{thm:criterion} with a maximal independent set $R$, for which $\abs R\ge n/(\Delta+1)$: for every $\Delta$, all sufficiently large claw-free graphs of maximum degree at most $\Delta$ satisfy the parity criterion. Line graphs are claw-free. If we replace Lemma~\ref{lem:canonical} by the polynomial bound for the gap of the Glauber dynamics obtained in the proof of~\cite[Theorem~1]{DGM}, the same choice of $R$ gives the criterion for all sufficiently large graphs of maximum degree at most $\Delta$ and bipartite pathwidth (the largest pathwidth of a bipartite induced subgraph) at most $p$, for fixed $\Delta$ and $p\ge2$. By~\cite[Lemma~13]{DGM} this includes the fork-free graphs, with $p=\max(4,\Delta+2)$, since a graph of maximum degree at most $\Delta$ does not contain $K_{\Delta+1,\Delta+1}$.
\end{remark}

\subsection{Forests, ideals of posets, hard squares}

\begin{corollary}\label{cor:forest}
For every $\Delta$, all sufficiently large forests $F$ of maximum degree at most $\Delta$ have a Hamilton path in $\I(F)$, and a Hamilton cycle if and only if $s(F)=0$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:positive}(ii) it suffices to know that $s(F)\in\{-1,0,1\}$ for every forest; this is a theorem of Levit and Mandrescu~\cite{LM}, with the following short proof. If $F$ is empty, $s(F)=1$; if it has an isolated vertex, $s(F)=0$. Otherwise let $u$ be the neighbour of a leaf. Then $s(F)=s(F-u)-s(F-u-N(u))$, and $s(F-u)=0$ because the leaf is isolated in $F-u$. We conclude by induction.
\end{proof}

The same criterion holds for the lists of the order ideals of a large poset of height at most two whose comparability graph $H$ has bounded degree. Indeed, let $V_1$ be the set of minimal elements, and $V_2$ its complement; $H$ is bipartite, and $S\mapsto(V_1\sm S)\cup(V_2\cap S)$ is a bijection from the independent sets of $H$ to the ideals, which preserves adjacency and multiplies signs by $(-1)^{\abs{V_1}}$.

For pieces of the square grid, $s(H)$ has been studied in statistical physics (``hard squares''). Jonsson~\cite{Jon} proved that $s(C_a\sq C_b)=1$ for coprime $a,b\ge3$. So for $ab$ large $\I(C_a\sq C_b)$ has a Hamilton path but no Hamilton cycle, by Theorem~\ref{thm:positive}(i). Other grid graphs with $s\in\{-1,0,1\}$ are in~\cite{BLN}. For the $4\times4$ grid $s=2$, so there is no Hamilton path.

\section{Questions}\label{sec:questions}

1. \emph{The threshold.} Let $\Delta_*$ be the least $\Delta$ such that arbitrarily large graphs of maximum degree at most $\Delta$ violate the parity criterion. We have proved $8\le\Delta_*\le38$, and do not claim that $38$ is optimal, even for our kind of construction. What is $\Delta_*$? For $\Delta=8$ our method leads either to a set $R$ such that $H[R]$ has maximum degree $2$, or to a graph $H[A]$ of maximum degree $6$. In the first case the components of $H[R]$ can be triangles; as $s(K_3)=-2$, freezing factors then changes the signed sums. In the second one the mixing can be exponentially slow~\cite{DFJ}. 

2. \emph{Matchings.} For large graphs $H$ of bounded degree, does a perfect matching in $\I(H)$, or a $2$-factor, imply a Hamilton cycle?

3. \emph{Bipartite graphs.} Apart from $K_1$, for which $\I(K_1)$ is a single edge, we know no bipartite graph that violates the parity criterion; an exhaustive search (\texttt{program/small\_graphs.py}) found none with at most ten vertices. Is there one?

4. \emph{Effectivity and counting.} Can the thresholds be made explicit? How many Hamilton cycles does $\I(H)$ have?

\section{Formal verification}\label{sec:formal}

The main results on both sides have been formalised in Lean~4 with the library Mathlib (version 4.36.0 of both). The code is in the folder \texttt{independent-sets-gray/lean} of the repository \url{https://github.com/emmavine/asymptotic-combinatorics}. Only the standard axioms are used (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}).

\emph{Necessity and counterexamples} (modules \texttt{IndepGray}). The definitions and the statement are in \texttt{IndepGray.Statement}. Both implications in \eqref{eq:necessary} are proved (\texttt{cycle\_necessary}, \texttt{path\_necessary}). The theorem \texttt{mainStatement} says that there is $m_0$ such that for every $m\ge m_0$ there is a connected graph $H$ with $59m+5$ vertices, maximum degree at most $38$ and $s(H)=0$, such that $\I(H)$ has neither a Hamilton cycle nor a Hamilton path. This is a variant of Theorem~\ref{thm:negative}. All groups of type $A$ are ordinary, and the sign is changed by an auxiliary graph, formed by a path $v\,w\,t_1$ and a triangle $t_1t_2t_3$: its signed sum is $1$, and $-1$ without $v$. The vertex $v$ is joined to the right side of the group $0$, which loses its edges coming from $\beta$. Moreover $\rho$ is fixed, and the count is organised differently.

\emph{Positive results} (modules \texttt{IndepPos}). Theorem~\ref{thm:criterion} (\texttt{pairStatement}, in \texttt{Pair.Main}) and Theorem~\ref{thm:positive}(i) (\texttt{degree\_seven}, in \texttt{Five.Main}), (ii) (\texttt{bipartiteStatement}, in \texttt{Bipartite}) and (iii) (\texttt{matchingStatement}, in \texttt{Matchings}) are proved without additional hypotheses: Theorem~\ref{thm:real} is itself proved in Lean (modules \texttt{ArcMarginals}, from the project of~\cite{Vin26}). Lemma~\ref{lem:canonical} is \texttt{gap\_of\_narrow}, in \texttt{Narrow}; Lemma~\ref{lem:influence} and Proposition~\ref{prop:five} are \texttt{row\_sum}, in \texttt{Five.Influence}, and \texttt{gap}, in \texttt{Five.Gap}. The formal proofs follow the plan of Sections~\ref{sec:truncation} to~\ref{sec:applications}, but not every argument.

\emph{Not verified:} Theorem~\ref{thm:negative} itself, with its $59m-4$ vertices, its threshold $300\,000$ and its assertions on matchings; Proposition~\ref{prop:explicit}; the exceptions of Section~\ref{sec:intro}, hence the bound $n_0\ge34$; Remark~\ref{rem:claw} and the last subsection of Section~\ref{sec:applications}.

\emph{Audit.} The formal statements and the project have been audited by a separate AI agent, which had written neither the statements nor the proofs, but prepared the public version of the code. No human expert has audited them.

\section*{Declaration}

\emph{Use of AI tools.} This work relies heavily on AI systems. The ideas and the first proofs come in part from Astra~6.3. The proofs were then checked, reorganised and completed, and the text, the programs, the bibliography and the Lean formalisation were prepared, with Claude Opus~5.6 and Claude Sonnet~5.6 (Anthropic), used through Claude Code. The author directed the work. No independent human expert has reviewed the paper or the formal project; the latter has been audited by a separate AI agent only (Section~\ref{sec:formal}).

\renewcommand{\bibliofont}{\footnotesize}
\bibliographystyle{alphaurl}
\bibliography{references}

\end{document}